\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.08in,headheight=16pt]{geometry}
\IfFileExists{glyphtounicode.tex}{\input{glyphtounicode}\pdfgentounicode=1}{}
\usepackage{amsmath,amsthm,amssymb,xcolor,fancyhdr,url}
\usepackage[expansion=false]{microtype}
\definecolor{pine}{RGB}{10,89,84}
\usepackage[colorlinks,allcolors=pine,pdftitle={Every convex semialgebraic set in three dimensions is a spectrahedral shadow},pdfauthor={Jeffery Kline}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Every convex semialgebraic set in three dimensions\\is a spectrahedral shadow\par}
\vspace{10pt}
{\large Jeffery Kline\par}
\vspace{4pt}
{\small January 3, 2027\\[3pt]Version 1.0.0\quad\href{https://doi.org/10.5281/zenodo.25933685}{doi:10.5281/zenodo.25933685}\\[2pt]First public release and DOI: January 3, 2027 (UTC)\par}
\end{center}
\vspace{6pt}
\begin{abstract}
A spectrahedral shadow is the set of solutions of a linear matrix inequality after some of its variables have been projected away; these are the sets over which semidefinite programming optimizes. Every spectrahedral shadow is convex and semialgebraic. Helton and Nie conjectured the converse. Scheiderer proved it in the plane, and later showed that it fails in general, with a counterexample of dimension 14 and a reported one of dimension 11. He asked for the smallest dimension of a counterexample, and whether it is three.

We prove that every convex semialgebraic subset of $\mathbb R^3$ is a spectrahedral shadow. The set may be unbounded, need not be closed, and its boundary may have singular points and points of zero curvature. So the smallest dimension of a counterexample is at least four. As a consequence, every convex semialgebraic cone in $\mathbb R^4$, and in particular every hyperbolicity cone in $\mathbb R^4$, is a spectrahedral shadow. Netzer and Sanyal had proved this for hyperbolicity cones with smooth boundary, in any number of variables.

The proof verifies Scheiderer's criterion, which asks that certain affine functions, evaluated at points over real closed fields, be sums of squares in a tensor product. By the work of Helton and Nie, the difficulty lies at singular boundary points and at points of zero curvature. We handle these with a lemma that turns a leading-order certificate with an exact quadratic zero into a sum of squares, together with Scheiderer's theorem on convex hulls of curves. Three dimensions enter twice: the remaining extreme points lie on curves, and at most four leading terms can occur.

Lean 4 checks selected finite steps of the proof; no numbered result is formalized in full.
\end{abstract}
\section*{Introduction}\label{sec:intro}

A \emph{spectrahedron} is the set of points $x\in\mathbb R^m$ at which a symmetric matrix $A_0+\sum_i x_iA_i$ is positive semidefinite. A \emph{spectrahedral shadow} is a linear image of a spectrahedron; equivalently, it is a set of the form
\[
 \Bigl\{x\in\mathbb R^n:\ \exists y\in\mathbb R^m,\ \ A_0+\sum_{i=1}^n x_iA_i+\sum_{j=1}^m y_jB_j\succeq0\Bigr\}
\]
with real symmetric matrices of one size. These are the sets over which semidefinite programming optimizes, and they are also called semidefinitely representable sets. Every spectrahedral shadow is convex and semialgebraic.

Helton and Nie conjectured the converse~\cite{heltonnie09}. They proved it for compact sets with nonsingular defining polynomials and positively curved boundary, in every dimension~\cite{heltonnie09,heltonnie10}; Scheiderer proved it, with second-order cone representations, for compact sets whose boundary is Nash-smooth with strictly positive curvature~\cite[Theorem~1.2]{sch-smooth}. Scheiderer proved it in the plane~\cite[Theorem~6.8]{sch-curves}, for convex semialgebraic cones in $\mathbb R^3$~\cite[Corollary~6.9]{sch-curves}, and for closed convex hulls of semialgebraic sets of dimension at most one in every dimension~\cite[Theorem~6.1]{sch-curves}. He then showed that the conjecture is false in general~\cite{sch-shadows}: there are convex semialgebraic sets of dimension~$14$ that are not spectrahedral shadows, and he reported a construction in dimension~$11$. A preprint of January 2027, which we have not checked, reports one in dimension~$10$~\cite{hexagon-ten}. Scheiderer asked~\cite[Question~5.1]{sch-shadows}:
\begin{quote}
``What is the smallest dimension of a convex semi-algebraic set without semidefinite representation? \ldots\ We expect that the true answer should be much less. Is it three?''
\end{quote}
We show that the answer is not three.

\begin{theorem}\label{thm:main}
Every convex semialgebraic subset of $\mathbb R^3$ is a spectrahedral shadow.
\end{theorem}

The set may be unbounded, it need not be closed, and its boundary may have singular points and points of zero curvature. So the smallest dimension of a convex semialgebraic set that is not a spectrahedral shadow is at least four. Scheiderer's examples show that it is at most~$14$, and at most~$11$ by his more technical construction.

Theorem~\ref{thm:main} implies the same statement for cones one dimension up (Section~13).

\begin{corollary}\label{cor:cones}
Every convex semialgebraic cone in $\mathbb R^4$, closed or not, is a spectrahedral shadow. In particular, the open and the closed hyperbolicity cones of every hyperbolic form in four variables are spectrahedral shadows.
\end{corollary}

For hyperbolicity cones this has a history. By the Helton--Vinnikov theorem every hyperbolicity cone in three variables is a spectrahedron~\cite{hv,lpr}. From four variables on, Scheiderer noted that it was not known whether every hyperbolicity cone is a spectrahedral shadow~\cite[$\S$5.4]{sch-shadows}, and in 2025 he called this question ``completely open in general''~\cite{sch-smooth}. Netzer and Sanyal had proved it for hyperbolicity cones with smooth boundary, in any number of variables~\cite{netzersanyal}, and Scheiderer sharpened their result to second-order cone representations~\cite{sch-smooth}. A preprint of October 2026, which we have not checked, reports hyperbolicity cones without semidefinite lifts in high dimension~\cite{openai-hyp}. Corollary~\ref{cor:cones} needs no smoothness, and settles the question in four variables.

\subsection*{What the proof overcomes}

By the results of Helton and Nie, a compact convex semialgebraic set that is not a spectrahedral shadow must have a singular boundary point or a boundary point of zero curvature~\cite[$\S$5.3]{sch-shadows}. In three dimensions singular points can form curves and points of zero curvature can form curves and surfaces, and there both the curvature method and the curve theorem stop. The proof handles them with a local certificate at a generic contact point, which may be infinitely close to such points.

\subsection*{How the proof goes}

We use Scheiderer's characterization of spectrahedral shadows~\cite[Corollary~3.19]{sch-tensor}. A closed convex semialgebraic set $K\subseteq\mathbb R^n$ is a spectrahedral shadow exactly when, for every real closed field $R\supseteq\mathbb R$, every affine function $f$ nonnegative on $K$ over $R$ and every point $b$ of $K$ over $R$, the element $f^{\otimes}(b)$ of $R\otimes_{\mathbb R}R$ is a sum of squares. The proof verifies this condition for compact bodies in $\mathbb R^3$ and then extends the result to all convex semialgebraic sets.

\begin{itemize}
\item Section~1 reduces the condition to pairs of extreme points, one of the body and one of its polar. Pairs involving a point on a semialgebraic curve are settled by Scheiderer's theorem on convex hulls of curves. Pairs of different type are separated by an auxiliary body whose extreme points again lie on curves. What remains is a single point $b$ of transcendence degree two on a curved part of the boundary, paired with its own supporting plane.
\item Sections~2--4 are algebraic. Lemma~1 writes finitely many elements of the relevant real closed field jointly as monomials times Nash units. Lemma~2, the main tool, is a finite Gram margin: a leading-order certificate whose principal polynomial has an exact quadratic zero absorbs every change of Nash units, so it lifts to a sum of squares in the tensor product. Section~4 lifts sums of squares through two radial jets.
\item Sections~5--10 classify the leading terms of the slack $f^{\otimes}(b)$ at the remaining contact. In three dimensions at most four products are leading, which forces an exact quadratic zero and brings Lemma~2 into play. A case analysis by rational rank, by the position of the fourth term, and by a curvature test produces the certificate in every case.
\item Section~12 extends the compact case to unbounded and nonclosed sets, using Netzer's results on faces and interiors of spectrahedral shadows~\cite{netzer} and exact convex hulls of curves. Section~13 derives Corollary~\ref{cor:cones} from Theorem~\ref{thm:main} by homogenizing eight three-dimensional sections.
\end{itemize}

Three dimensions enter in at least two essential ways. Extreme points that do not have transcendence degree two lie on curves, which is what Scheiderer's curve theorem handles; in $\mathbb R^4$ they can lie on surfaces. And with at most four leading products a nonnegative principal polynomial vanishes to order exactly two; in $\mathbb R^4$ it can vanish to order four, and Lemma~2 does not apply.

\subsection*{What the theorem does not say}

The proof is not constructive in any practical sense: it gives no bound on the size of the semidefinite representation, and it does not produce one. It rests on Scheiderer's criterion~\cite{sch-tensor} and curve theorem~\cite{sch-curves}, on Netzer's results~\cite{netzer}, and on the Abhyankar--Jung theorem of Parusi\'nski and Rond~\cite{pr}, and on standard facts of semialgebraic geometry, algebra and several complex variables~\cite{conrad,coste,lebl,rond,stacks,swan}; we have checked their statements against the sources but not their proofs.

Lean~4 checks selected finite steps of the proof (Section~14); no numbered result is formalized in full.

The proof from Section~1 on keeps the numbering under which it was reviewed, so that the review record in the release repository refers to the same sections and equations.

\section*{\texorpdfstring{The proof of Theorem~\ref{thm:main}}{The proof of Theorem 1}}

\textbf{Theorem C1} (Theorem~\ref{thm:main})\textbf{.} Every convex semialgebraic subset of \(\mathbb R^3\) is a spectrahedral shadow. The set may be unbounded or nonclosed.

\textbf{Organization.} Section 1 reduces the compact case to the tensor of a generic contact element with itself. Sections 2--4 give the preparation, finite sum-of-squares margin and relative lifting lemmas. Sections 5--7 classify the leading terms and choose coordinates. Sections 8--10 construct the certificates, $\S$11 closes the compact case, and $\S$12 treats arbitrary sets. The labels on steps and equations are local references in this document.

\textbf{Notation guide.} A subscript \(a\) on a field element always designates the first tensor factor and \(b\) the second. In a slack these are the normal and the point. The absolute tensor is over \(\mathbb R\). The relative tensor identifies the two copies of the radial field \(L\). The maps and the two bounded coefficient rings are defined in 3A. In $\S$4, \(\pi\) identifies only the radial data, whereas \(\mu\) multiplies the two sides on the ordinary diagonal. A relative first jet is computed by differentiating \textbf{before} applying \(\pi\). Letters \(A,J\) in the lifting argument are the relative value and first derivative. The radial ratio is \(r=u_b/u_a\), and the angular ratio in rational rank two is \(Z=w_b/w_a\).

\section*{Dependencies and notation}

\textbf{D0. Conventions.} A spectrahedral shadow, also called a semidefinite representable set, has a description
\[
  \{x\in\mathbb R^n:\exists y\in\mathbb R^m,\quad
               A_0+\sum_i x_i A_i+\sum_j y_j B_j\succeq0\}
\]
with finite real symmetric matrices. This is equivalent to a linear image of a spectrahedron. Affine equations may be imposed by pairs of scalar inequalities. Block sums and extra variables thus give finite intersections, affine images and inverse images. A body is a compact convex set with nonempty interior in the indicated ambient space. All convex hulls are finite convex combinations unless a closure is specified. All tensor products are algebraic. SOS means a finite sum of squares in the indicated ring.

\textbf{D1. Tensor criterion --- CITED.} Scheiderer, \href{https://arxiv.org/pdf/2004.04196v2\#page=15}{arXiv:2004.04196v2, $\S$$\S$3.2, 3.7 and Corollary 3.19}. For any closed convex semialgebraic \(K\subseteq\mathbb R^n\), let \(P_K\) be the cone of affine polynomials nonnegative on \(K\). A subscript \(R\) means semialgebraic extension to a real closed field \(R\supseteq\mathbb R\). For \(f=c_0+\sum c_i X_i\), set \(f^\otimes(b)=1\otimes c_0+\sum b_i\otimes c_i\). The precise equivalence is
\[
 \begin{aligned}
 &K\text{ is a spectrahedral shadow}\\
 &\quad\Longleftrightarrow\quad
 \forall R\supseteq\mathbb R\text{ real closed},\
 \forall f\in(P_K)_R,\ \forall b\in K_R:\quad
 f^\otimes(b)\in\sum (R\otimes_{\mathbb R}R)^2 .
 \end{aligned}
\]
There is no further uniform rank or length condition in this corollary. We interchange tensor factors, an algebra isomorphism preserving SOS.

\textbf{D2. Curve hulls --- CITED.} Scheiderer, \href{https://arxiv.org/pdf/1208.3865v4\#page=17}{arXiv:1208.3865v4, Theorem 6.1}. For every real semialgebraic \(T\subseteq\mathbb R^n\) of dimension at most one, \(\overline{\operatorname{conv}}T\) has a semidefinite representation. The generating set need not be bounded.

\textbf{D3. Homogenization and the plane --- CITED.} In \href{https://arxiv.org/pdf/1208.3865v4\#page=19}{arXiv:1208.3865v4, $\S$6.2 and Lemma 6.6}, if \(K\subseteq\mathbb R^n\) is convex and has a semidefinite representation, its convex cone \(K^c=\{(t,tx):t\ge0,\ x\in K\}\) has one too. We use this for nonempty \(K\) and give the pencil explicitly. In \href{https://arxiv.org/pdf/1208.3865v4\#page=19}{the same version, Theorem 6.8}, every convex semialgebraic subset of \(\mathbb R^2\) has a semidefinite representation. This includes all closure conventions.

\textbf{D4. Relative interiors --- CITED.} Netzer, \href{https://arxiv.org/pdf/0907.2764v3\#page=4}{arXiv:0907.2764v3, Proposition 3.2}. If \(S\) has a semidefinite representation then \(\operatorname{relint}S\) has one as well. The elementary matrix device in \href{https://arxiv.org/pdf/0907.2764v3\#page=3}{the same version, Proposition 2.6} is
\[
 \exists\lambda\in\mathbb R:\ 
 \begin{pmatrix}A&B^t\\ B&\lambda I_m\end{pmatrix}\succeq0
 \ \Longleftrightarrow\ A\succeq0,\quad\ker A\subseteq\ker B
\]
for real symmetric \(k\times k\) matrix \(A\) and real \(m\times k\) matrix \(B\). We give the argument for our use in 12J.

\textbf{D5a. Ordered fields --- CITED.} By \href{https://www.math.uchicago.edu/~swan/expo/Tarski.pdf\#page=2}{Swan, Tarski's Principle, Theorem 3.2(2) and Corollary 3.3}, every first-order formula over real closed fields admits a quantifier-free equivalent, and extensions of real closed fields preserve truth of formulas with parameters in the smaller field. By \href{https://www.math.uchicago.edu/~swan/expo/Tarski.pdf\#page=6}{Corollaries 4.13--4.14}, two real closures inducing the same ordering on the base are isomorphic over the base, and the relative algebraic closure of a subfield in a real closed field is real closed. Thus elements uniquely defined over a field in an ordered real closed extension lie in its relative real closure.

\textbf{D5b. Semialgebraic geometry --- CITED.} The following statements use Coste, \emph{An Introduction to Semialgebraic Geometry}.

\begin{itemize}
\item \href{https://perso.univ-rennes1.fr/michel.coste/polyens/SAG.pdf\#page=49}{Theorem 3.6 and Corollary 3.8} give a finite decomposition of a semialgebraic set compatible with any finite list of semialgebraic subsets. The cells are Nash manifolds semialgebraically diffeomorphic to open cubes, with relative closures made up of the cell and cells of smaller dimension. In particular a zero-dimensional set is finite, and one of dimension at most one splits into points and continuous open arcs. A Nash function is analytic and semialgebraic. For a Nash map on an open smooth part one may refine by the semialgebraic conditions on derivative minors to get constant rank on the resulting open parts.
\item \href{https://perso.univ-rennes1.fr/michel.coste/polyens/SAG.pdf\#page=56}{Proposition 3.16 and Theorem 3.18} give \(\dim\overline A=\dim A\), \(\dim(\overline A\setminus A)<\dim A\) for nonempty \(A\), and \(\dim f(A)\le\dim A\) for a semialgebraic map, with equality if it is injective.
\item \href{https://perso.univ-rennes1.fr/michel.coste/polyens/SAG.pdf\#page=57}{Theorem 3.20} identifies semialgebraic dimension with the algebraic dimension of the Zariski closure. Thus an extended point in a real semialgebraic set of dimension \(d\) has transcendence degree at most \(d\) over the reals. Conversely the real algebraic locus of a tuple of transcendence degree \(d\) has real dimension at most \(d\), by the dimension of its prime ideal quotient.
\item \href{https://perso.univ-rennes1.fr/michel.coste/polyens/SAG.pdf\#page=62}{Theorem 4.1 and Corollary 4.2} give semialgebraic triviality over a finite partition of the base of a continuous semialgebraic map. In particular the locus of fibers of dimension \(d\) is semialgebraic of dimension at most the dimension of the source minus \(d\).
\end{itemize}

\textbf{D5c. Classical background --- RECALLED.} We use the inverse and constant rank theorems, existence of supporting hyperplanes at boundary points of a body, and the finite-dimensional theorem that a compact convex set is the convex hull of its extreme points. Carath\'eodory's theorem bounds the number of points required in a convex combination in \(\mathbb R^n\) by \(n+1\).

\textbf{D6. Algebraic germs --- CITED.} For real algebraic power series use Rond, \href{https://arxiv.org/pdf/1506.04717v4\#page=31}{arXiv:1506.04717v4, Lemma 2.29} in its field case. For a field \(k\), the subring of \(k[[X]]\) algebraic over \(k[X]\) is the henselization of \(k[X]_{(X)}\). By \href{https://arxiv.org/pdf/1506.04717v4\#page=74}{Definitions 8.5, 8.8 and Theorem 8.6} the henselization is the filtered direct limit of local \'etale neighborhoods inducing the same residue field, and every \'etale map between local rings is standard \'etale. In the presentation used here one localizes a monic one-variable polynomial extension at a prime where the derivative is invertible. This yields the finite polynomial system in Lemma 1.

\textbf{D7. Analytic and field facts --- CITED.} Parusi\'nski--Rond, \href{https://arxiv.org/pdf/1103.2559v2\#page=2}{arXiv:1103.2559v2, Proposition 2.1}, gives the analytic Abhyankar--Jung assertion. A monic polynomial with convergent complex analytic coefficients and discriminant a coordinate monomial times a unit splits into analytic linear factors after common power substitutions in the coordinates of the divisor. The covering proof needed here is included in Lemma 1. We use the holomorphic implicit function theorem in the form that an invertible auxiliary Jacobian gives a unique local holomorphic solution through the given point, \href{https://math.okstate.edu/people/lebl/scv-s19/scv.pdf\#page=27}{Lebl, Theorem 1.3.8}. A derivation extends uniquely to a separable algebraic field extension, by \href{https://kconrad.math.uconn.edu/blurbs/galoistheory/separable2.pdf\#page=4}{Conrad, Separability II, Theorem 4.1} applied to simple extensions and then by uniqueness. Over a valuation ring a module is flat if and only if it is torsion-free, \href{https://stacks.math.columbia.edu/tag/0539}{Stacks Project, Lemma 15.22.10, Tag 0539}.

\section*{1. Reduction to a single contact element}

\textbf{1A. Statement.} Let \(K\subset\mathbb R^3\) be a semialgebraic body. Translate to \(0\in\operatorname{int}K\), and write \(K^\circ=\{c:c\cdot x\le1\ \forall x\in K\}\). For any real closed \(\mathbb F\) of transcendence degree two over \(\mathbb R\), consider a point \(b\) of transcendence degree two on a smooth positive-curvature boundary patch of \(K\) and its unique normalized support \(b^*\in K^\circ_{\mathbb F}\), with \(b^*\cdot b=1\). It suffices for representability of \(K\) that for every such contact
\[
 1\otimes1-\sum_{i=1}^3 b_i^*\otimes b_i
 \in\sum(\mathbb F\otimes_{\mathbb R}\mathbb F)^2 . \tag{1}
\]
Here patches and bodies are defined over \(\mathbb R\) and evaluated in the extension. Two tuples have the same type if they satisfy precisely the same semialgebraic tests with real coefficients.

\textbf{1B. Extreme pairs --- PROVED.} The compact body is closed, convex and semialgebraic, as required by D1. Fix a real closed extension \(R\supseteq\mathbb R\). The base extension \((P_K)_R\) is exactly the affine functions nonnegative on \(K_R\), by quantifier elimination. If \(c_0=0\) the function is zero by the interior ball. Otherwise \(c_0>0\) and \(f=c_0(1-a\cdot X)\) with \(a\in(K^\circ)_R\). The polar is compact, convex and semialgebraic by the ball bounds and quantifier elimination.

The real finite-dimensional extreme-point representation, with at most four terms per point, transfers since extremality is a first-order condition. For decompositions \(a=\sum_i\lambda_i a_i,\ b=\sum_j\mu_j b_j\), the transposed tensor is the sum of the extreme-pair tensors times \((c_0\lambda_i)\otimes\mu_j\). These multipliers are squares. This accounts for \emph{every} quantified pair. More explicitly put \(S(a,b)=1\otimes1-\sum_k a_k\otimes b_k\). Then
\[
 c_0\otimes1+\sum_k c_k\otimes b_k
   =\sum_{i,j}((c_0\lambda_i)\otimes\mu_j)S(a_i,b_j).
\]

\textbf{1C. Low-dimensional loci.} For an extreme point in a semialgebraic locus of dimension at most one, take the compact hull of the closure of the locus inside the relevant body. It is closed and convex, and semialgebraic by Carath\'eodory. It is a shadow by D2. The other point gives a nonnegative affine functional there, so the necessity direction applies, with transposition if needed. Transcendence degree at most one suffices by taking the real algebraic locus of the point and intersecting with the body. Hence we may assume \(a\in(K^\circ)_R,\ b\in K_R\) are extreme and both have transcendence degree two. Extreme points lie on the boundaries, which have dimension two.

\textbf{1D. Regular contacts.} Such extreme points lie on smooth Nash patches of positive Gaussian curvature. To see this, discard lower-dimensional strata and work in the relative interior of the semialgebraic extreme locus in the boundary. On a patch of constant Gauss rank below two, a positive-dimensional fiber has the same supporting plane, and constant rank gives a smooth arc through the point in the fiber. In the graph coordinates the gradient fiber is convex. A locally smooth convex fiber of positive dimension without boundary at the point contains a segment with the point in its relative interior. This contradicts extremality. The discarded loci have dimension at most one. A point of positive curvature has a singleton supporting face, since a segment starting there is impossible. Polar contact gives mutually inverse local Nash maps by nonsingularity of the second fundamental form, or by the inverse function theorem on the Gauss map. The same holds over the extension.

\textbf{1E. Distinguishing the supports.} Let \(b^*\) be the unique normalized polar support at \(b\). If \(a,b^*\) have different complete semialgebraic types over the reals, there is a relatively open semialgebraic patch \(U\) of the smooth positive-curvature polar locus containing \(a\) and excluding \(b^*\), over the extension. Indeed a distinguishing semialgebraic set can be replaced by its relative interior at the generic point \(a\). Take the frontier \(D=\overline U\setminus U\) in the polar boundary. Its dimension is at most one.

For the given \(b\), the maximum of \(c\cdot b\) on \(\overline U\) is attained on \(D\). An interior maximum forces \(b\) in the outward normal direction by the second derivative test and positive curvature. The normalized outward contact point is then \(b\), since the ray meets \(\partial K\) just once. This would give \(c=b^*\). Equivalently these are real assertions quantified over \(b\) and transferred. Define the auxiliary set
\[
 L=\{x:c\cdot x\le1\text{ for every }c\in D\}.
\]
It need not satisfy all the \(U\)-inequalities everywhere. We only need a compact auxiliary hull containing \(b\) over \(R\) and satisfying the inequality from \(a\).

\textbf{1F. Auxiliary hull.} Intersect \(L\) with a large box containing \(K\) in its interior, obtaining \(L_0\). Take
\[
 W=\{x\in\partial L_0:\ c\cdot x\le1\text{ for all }c\in\overline U\}.
\]
Put \(Q=\operatorname{conv}(\{0\}\cup W)\). Since \(K\subset L_0\), the farthest point \(\lambda b\) of \((L_0)_R\) on the ray through \(b\) has \(\lambda\ge1\). By 1E,
\[
 \max_{c\in(\overline U)_R}c\cdot(\lambda b)
   =\lambda\max_{c\in D_R}c\cdot b\le1 .
\]
Thus \(\lambda b\in W_R\) and \(b\in Q_R\). The real hull \(Q\) is compact convex semialgebraic by compactness of its generator and Carath\'eodory. To see that \(Q\) is a shadow, consider the active normals. Every smooth boundary patch of \(L_0\) has Gauss image of dimension at most one, as an active inequality from \(D\) or the box supplies its normal. On the two-dimensional open strata of \(W\), after constant-rank stratification, the same fiber argument as above produces segments through each point in \(W\). All extreme points of the hull therefore lie in a semialgebraic set of dimension at most one, whose closure is still in the hull. Apply D2 to the closure of the extreme locus, whose hull is the whole compact hull. The inequality from \(a\) holds throughout this hull, by the defining tests of \(W\). More precisely \(b\in Q_R\) and \(1-a\cdot x\ge0\) on \(Q_R\), so necessity in D1 gives \(S(a,b)\) SOS. This proves the cross-patch assertion without any assumption about the relative rates of approach to the patch frontier.

\textbf{1G. Matching types.} It remains to treat \(a\) of the same type as \(b^*\). The real closures of the generated ordered fields are then isomorphic over the reals by the map identifying the normalized supports. Both contact partners are definable from either one. We may therefore prove SOS for the tensor of the \textbf{same generic contact element} in two copies of one real closed field \(\mathbb F\) of transcendence degree two. Its two embeddings into the original extension send a proof there to the required certificate. In detail, choose the first embedding to send the support to \(a\), and the second to send the point to \(b\). Applying the induced tensor map to (1) gives \(S(a,b)\). This proves the stated reduction.

\section*{2. Lemma 1. Simultaneous preparation and a finite implicit presentation}

\textbf{2A. Statement.} In $\S$$\S$2--4 the letter \(F\) denotes a real closed field. In applications it will be \(\mathbb F\) from $\S$1 or a radial subfield.

Let \(F\) be real closed over \(\mathbb R\). Let \(B\) be its convex hull of \(\mathbb R\), \(v\) the associated valuation and \(\operatorname{st}\) the residue in \(\mathbb R\). Thus the elements of \(B\) are the bounded elements. The infinitesimals form the kernel \(\mathfrak m_B\) of standard part. We write \(v(0)=+\infty\). Existence of standard part follows by taking the supremum of the real lower bounds of a bounded element. The ring is a valuation ring since the inverse of any unbounded element is infinitesimal.

Suppose \(d=1\) or \(2\), \(x=(x_1,\ldots,x_d)\) consists of positive infinitesimals with rationally independent values, and \(F\) is algebraic over \(\mathbb R(x)\). In dimension one this statement can instead be applied just to the relative real closure of \(\mathbb R(x_1)\) in a larger field. Write \(x^\alpha=\prod_i x_i^{\alpha_i}\) using positive rational powers. Such powers exist uniquely by transfer from the reals. The relative algebraic closure of a subfield in a real closed field is real closed, by \href{https://www.math.uchicago.edu/~swan/expo/Tarski.pdf\#page=6}{Swan, Corollary 4.14}. Throughout, rational rank means the dimension over \(\mathbb Q\) of the divisible value group, which is divisible here by existence of positive rational powers. We write \(g\sim cM\) for \(\operatorname{st}(g/M)=c\ne0\).

For any finite list \(g_j\in F^\times\) the following hold.

\begin{enumerate}
\item There are common positive infinitesimal monomials \(X_i=x^{r_i}\), with the \(r_i\) a rational basis of \(\mathbb Q^d\), and real Nash units \(H_j\) at \(0\) such that
\end{enumerate}
\[
 g_j=x^{\alpha_j}H_j(X),\qquad \alpha_j\in\mathbb Q^d,\qquad H_j(0)\ne0 .
 \tag{A}
\]
Here a Nash germ is an analytic semialgebraic germ. Evaluation in \(F\) is by its semialgebraic graph.
\begin{enumerate}
\item Every bounded member of the list belongs to a \textbf{common finite implicit polynomial system} in positive infinitesimal monomial arguments, with auxiliary Jacobian invertible at the real center. The arguments may include redundant monomials. Every auxiliary value and every entry of the inverse Jacobian is bounded. The system realizes nonmonomial algebraic units as well as monomials.
\item The logarithmic derivations \(D_i=x_i\partial_{x_i}\) preserve bounded elements and send bounded elements to infinitesimals. For (A),
\end{enumerate}
\[
 \operatorname{st}(D_i g_j/g_j)=\alpha_{ji}.
 \tag{B}
\]
\begin{enumerate}
\item In the two-variable case \(x=(u,w)\), let \(L\) be the relative real closure of \(\mathbb R(u)\). If \(Tg=w\partial_w g\ne0\), then
\end{enumerate}
\[
 g=g_0+g_1,\qquad g_0\in L,\quad
 g_1\sim c u^a w^b,\quad b\ne0,\quad v(g_1)\ge v(g).
 \tag{C}
\]
This includes the case \(v(w)>N v(u)\) for every integer \(N>0\).

\subsection*{Proof of Lemma 1}

\textbf{2B. Step 1. A single monomial chart.} Distinct monomials in a polynomial have distinct values by independence. A unique term of least value cannot cancel, so \(x\) is algebraically independent. In particular when the original field has transcendence degree two and its rational value rank is two, the algebraicity hypothesis is automatic upon choosing \(u,w\) of independent values.

Choose for each \(g_j\) its minimal polynomial over \(\mathbb R(x)\) and clear coefficient denominators. Include all its nonzero coefficients and its discriminant in a finite family of polynomials in \(x\). The constant term is nonzero since \(g_j\ne0\). The discriminant is nonzero by characteristic zero, since an irreducible polynomial cannot share a nonconstant factor with its lower-degree nonzero derivative.

In each coefficient or discriminant, remove its least monomial. Each nonzero exponent difference \(\lambda\) now has strictly positive value \(\sum_i\lambda_i v(x_i)\). A single rational simplicial cone generated by vectors of strictly positive value contains this finite set. Here is a direct verification independent of the order rank. Add the coordinate vectors to the set. In dimension two find a real number \(t>0\) with \(\lambda_1+t\lambda_2>0\) for every vector. The vectors with second coordinate positive impose finitely many strict rational lower bounds and those with second coordinate negative impose upper bounds. Every lower bound is strictly smaller than every upper bound by the corresponding inequalities for \(v(x_2)\) in rational multiples of \(v(x_1)\). The zero-second-coordinate tests already hold. Thus a rational \(t\) works. All vectors are in an open half-plane, so the outer two rays of the finite set span the desired pointed cone and are independent. In dimension one use the positive ray.

Choose rational ray generators \(r_i\). Replace them by \(r_i/N\) with a common positive integer \(N\) so the coordinates of all differences in this basis are nonnegative integers and the original exponent vectors have integral, possibly negative, coordinates. We continue to call the variables \(X_i=x^{r_i}\) after this replacement. They are positive infinitesimals of independent values. Each selected coefficient and discriminant is a Laurent monomial in \(X\) times a polynomial with nonzero constant. These assertions are finite polynomial identities.

\textbf{2C. Step 2. Reduction to a monic analytic polynomial.} Normalize one minimal equation to be monic, of degree \(n\), with coefficients \(a_i\) on the terms of degree \(n-i\). Its nonzero coefficients and discriminant are Laurent monomials times analytic units near zero, since the leading coefficient has this property. Choose a sufficiently large nonnegative integral vector \(M\) and scale its root by \(X^M\). The new equation is
\[
 Q(X,Y)=Y^n+\sum_{i=1}^n a_i(X)X^{iM}Y^{n-i}.
\]
All its coefficients are holomorphic and the nonleading ones can be made zero at the origin. Its discriminant is the previous monic discriminant times \(X^{n(n-1)M}\) by the product of squared root differences. The constant term and discriminant are monomials with nonnegative exponents times holomorphic units. Shrink a complex polydisk to avoid zeros of those units. These steps justify the quasi-ordinary hypothesis even when a starting equation was nonmonic or had pole coefficients.

\textbf{2D. Step 3. Covering, ramification and extension.} The analytic input and its proof are \href{https://arxiv.org/pdf/1103.2559v2\#page=2}{Parusi\'nski--Rond, The Abhyankar--Jung Theorem, Proposition 2.1, pp. 2--3}. We give the argument for this application.

On the complement of the coordinate hyperplanes in the polydisk, the discriminant makes the \(n\) roots distinct. The holomorphic implicit function theorem gives \(n\) local sheets and the degree exhausts the roots. The base retracts coordinatewise to a product of circles. Continuation along its coordinate loops therefore gives commuting permutations of the sheets. Replacing each variable by its \(q\)-th power multiplies each loop by \(q\). A common multiple of all permutation orders for all equations kills monodromy. Continuation from any initial sheet now gives a single-valued holomorphic branch throughout the smaller punctured polydisk. This argument also works if only some coordinates were punctured, using loops in those coordinates alone.

On a smaller polydisk the monic coefficients are bounded. A root has magnitude at most \(1+\max_i|a_i X^{iM}|\), by the geometric sum bound on the nonleading terms. Hence each branch extends holomorphically across the coordinate divisor. Explicitly, in the product Laurent expansion, shrinking a contour for any coordinate with negative index forces that coefficient to zero by the uniform bound. This is the removable singularity step in the cited proof.

After ramification the product of all analytic roots equals the signed constant term, a monomial times a unit. Each coordinate variable is prime in the analytic local ring because its quotient is the analytic domain in the other variables. Peel each coordinate factor off a root which it divides until the product is a unit. All residual roots are units. Undo \(X^M\) and include the common ramification in the exponent basis. More explicitly, if the new variables after the power map are \(Y_i\) with \(X_i=Y_i^q\), a scaled root \(Y^\nu H(Y)\) gives the original root \(Y^{\nu-q M}H(Y)\). The substituted chart variables in the ordered field are \(Y_i=x^{r_i/q}\), still positive infinitesimals with independent values. Renaming them \(X_i\) yields the asserted joint exponents.

\textbf{2E. Step 4. Real branches and transfer.} On a connected small positive real box the roots are distinct. Complex conjugation permutes the branches by a constant permutation. A branch real at one point in this box is real everywhere there, and its rescaled analytic unit is real as a germ by uniqueness of the analytic expansion. The unit is algebraic over \(\mathbb R(X)\), since the root is algebraic and rescaling used monomials. We justify its semialgebraicity and the required simultaneous equations next, before transferring.

For \(A=\mathbb R[X]_{(X)}\), the algebraic power series over \(\mathbb R\) are \(A^h\) by \href{https://arxiv.org/pdf/1506.04717v4\#page=31}{Rond, Artin Approximation, Lemma 2.29, p. 31}. The filtered description of \(A^h\) and the local standard \'etale description are in \href{https://arxiv.org/pdf/1506.04717v4\#page=74}{Rond, Definition 8.5, Theorem 8.6 and Definition 8.8, p. 74}. Thus all finitely many Taylor series of our real units come from one local \'etale neighborhood with residue \(\mathbb R\). In standard form it is a localization at a real point of \(A[\theta]/(P)\), with \(P_\theta\) nonzero at that point. Write the finitely many outputs as fractions in \(X,\theta\) with denominators nonzero there. Clear base denominators, impose \(P=0\) and impose one equation \(b_i H_i-a_i=0\) per fraction. The auxiliary Jacobian is triangular with diagonal entries \(P_\theta,b_i\) up to nonzero real factors. If necessary introduce inverses by \(b_i V_i=1\). This still has invertible auxiliary Jacobian. The given analytic series agree with the unique local implicit branch because the formal solution is unique degree by degree. The branch is semialgebraic since the graph in small boxes is the unique solution of polynomial equations there, and projection preserves semialgebraicity. This also proves the finite implicit assertion for any finite list of real algebraic analytic germs.

For the holomorphic implicit function theorem in Steps 3--4 use \href{https://math.okstate.edu/people/lebl/scv-s19/scv.pdf\#page=27}{Lebl, Tasty Bits of Several Complex Variables, Theorem 1.3.8}. Restriction of the unique branch for real data gives the real analytic statement. For projection and transfer use \href{https://www.math.uchicago.edu/~swan/expo/Tarski.pdf\#page=3}{Swan, Tarski's Principle, Theorem 3.2 and Corollary 3.3}. In particular the assertion that the finite list of real branches exhausts all real roots on the small positive box is first order with real parameters. It therefore holds at our infinitesimal \(X\) in \(F\). The original \(g_j\) selects a branch on this list. The standard part of each evaluated unit is its nonzero real value at zero by transfer of continuity. This establishes (A) without evaluating an infinite series in \(F\).

If \(g_j\) is bounded, \(x^{\alpha_j}\) has nonnegative value. If the value is zero, \(\alpha_j=0\) by independence. Otherwise adjoin that monomial itself as a new infinitesimal argument for the implicit presentation and impose the product equation for \(g_j\). The same applies to finitely many bounded outputs at once. All inverse Jacobian entries are bounded by the adjugate formula and nonzero determinant residue. This proves assertion 2.

\textbf{2F. Step 5. Derivations.} Each \(D_i\) extends uniquely through the algebraic extension by separability, first on finite subextensions and then by uniqueness on overlaps. See \href{https://kconrad.math.uconn.edu/blurbs/galoistheory/separable2.pdf\#page=4}{Conrad, Separability II, Theorem 4.1}. Explicitly the value on a simple root \(b\) of a minimal polynomial \(p\) is \(-(D_i p)(b)/p'(b)\), where \(D_i p\) differentiates the coefficients. In an implicit system \(G(X,W)=0\) the corresponding identity is
\[
 D_i W=-G_W^{-1}G_X D_iX .
\]
Every argument \(X_l\) has \(D_i X_l=(r_l)_i X_l\) infinitesimal. The Jacobian coefficients on the right are bounded, so every auxiliary derivative is infinitesimal. This proves (B) by the product rule, as well as the bounded-element assertion. Applying the same assertion twice is legitimate since it holds for every bounded element.

\textbf{2G. Step 6. Removing preceding radial terms.} Here is a finite-support justification of (C). In the independent chart write the element as a Laurent monomial times a real algebraic convergent series. Each support index gives a distinct exponent pair in \(u,w\). Call an index radial if the \(w\)-exponent is zero. If all are radial, the logarithmic \(w\)-derivative as an analytic identity in the chart is zero, since the Euler derivation on each monomial multiplies it by its \(w\)-exponent. Step 5 identifies that identity with the field derivative. Thus the nonradial support is nonempty.

Any subset of \(\mathbb N^2\) has finitely many coordinatewise minimal pairs. When they are ordered by increasing first coordinate the second must strictly decrease. Each pair dominates some minimal pair by finite descent. A common Laurent shift does not affect this. Since the chart values are strictly positive, one of the finitely many minimal nonradial indices has least value among all nonradial indices.

If \(v(w)\le N v(u)\) for some integer \(N\), that least value is bounded above by a finite multiple of \(v(u)\). Radial exponents lie in a fixed discrete subgroup \((1/q)\mathbb Z\) and their values are bounded below by the value of the common Laurent prefactor, itself bounded below by a finite multiple of \(v(u)\). Only finitely many radial terms precede the least nonradial one. Subtract their sum as \(g_0\in L\).

To see rigorously that the least remaining term gives the value in \(F\), group the remaining convergent series by its finitely many coordinatewise minimal monomials. Assign each term to the first minimal monomial dividing it. The selection of all terms in a coordinatewise upper rectangle deletes finitely many rows or columns. Such deletions preserve algebraic analyticity. Indeed the finite slices are partial derivatives specialized at zero, algebraic by the implicit Jacobian formula and specialization of the same nonsingular system. Intersections are rectangles too, so finite subtraction implements the assignment. Divide each group by its minimal monomial. This gives a convergent algebraic unit, since division is analytic by the support and preserves algebraicity. We now have a finite sum of monomials times units. The uniquely least monomial survives by Step 4. This argument applies to the original series and the remainder alike. In particular \(v(g_1)\ge v(g)\).

If \(v(w)>N v(u)\) for all \(N\), a positive exponent difference has either positive \(w\)-exponent or zero \(w\)-exponent and positive \(u\)-exponent. In Step 1 use rays \((1,0)\) and \((-M,1)\) for sufficiently large integer \(M\), then take the prescribed roots. The chart has \(X_1=u^\lambda,\ X_2=u^{-\mu}w^\nu\) with \(\lambda,\nu>0\). If the leading \(w\)-exponent is nonzero use \(g_0=0\). Otherwise the prefactor is radial. Subtract that prefactor times \(H(X_1,0)\) as \(g_0\in L\). It is algebraic in the one radial argument by the implicit system. The remaining nonzero terms have strictly positive \(w\)-exponent. The finite grouping just proved gives (C), even if the entire removed slice precedes the first nonradial term.

\textbf{Reapplying (A).} In either case the grouping proves the leading equivalence in (C). To write \(g_1=c u^a w^b V\) with \(V\) a Nash unit as used in 8A and 8G, reapply (A) to the enlarged finite list including \(g_1\) and \(V=g_1/(c u^a w^b)\). Ratios of the grouped monomials need not be analytic monomials in the current chart. In the new common chart \(v(V)=0\) forces its monomial prefactor in (A) to be 1 by independence, and \(\operatorname{st}V=1\) by (C). This changes neither \(u,w\) nor their logarithmic derivations. This proves (A)--(C) and the implicit presentation assertion.

\textbf{2H. Strip preparation in rational rank one.} If \(F\) has transcendence degree two but value group \(\mathbb Q v(u)\), assertion (A) in one variable applies to \(L\), not to arbitrary elements of \(F\). The requisite finite two-parameter version uses a strip. For clarity let \(Y\) be transcendental over \(L\), \(F\) algebraic over \(L(Y)\). For finitely many nonzero elements take the finite polynomial data of Step 1 over \(\mathbb R(u,Y)\), omitting identically zero coefficients. Factor these polynomials in \(Y\) over \(L[i]\), which is algebraically closed by transferring the fundamental theorem of algebra degree by degree to real and imaginary parts over \(L\). Adjoin 0 to the list of roots. For \(\xi=c+id\) put \(v(Y-\xi)=\min(v(Y-c),v(d))\), as follows by summing the two real squares. Take a root maximizing that value. Starting from its real part \(c\), cancel the leading residue of \(Y-c\) by subtracting a real constant times \(u^\gamma\) from \(Y-c\), where \(\gamma=v(Y-c)/v(u)\in\mathbb Q\). Thus a \(\phi\in L\) satisfies \(v(Y-\phi)>\max_\xi v(Y-\xi)\). Choose rational \(\lambda\) strictly in the intervening gap in units \(v(u)\). In
\[
 Y=\phi+u^\lambda z
\]
the parameter \(z\) is infinitesimal. Each factor is \((\phi-\xi)(1+u^\lambda z/(\phi-\xi))\), with the ratio multiplying \(z\) infinitesimal. Steps 1--4 in one variable applied to real and imaginary parts gives convergent Laurent--Puiseux descriptions of the finitely many radial coefficients. Thus the polynomial data become powers of \(u\) times analytic units in \(u^{1/N},z\). Repeat Steps 2--4 with only the radial coordinate punctured. This gives a joint presentation in \(u^{1/N},z\), after any required further radial root. It supplies a bounded radial derivative at fixed \(z\) for those units. It does not make \(z\) a radial monomial. A prescribed finite set of semialgebraic sign tests can be accommodated by including the nonzero polynomials in quantifier-free descriptions. One may include tests fixing the indices of real roots in the chosen list of algebraic functions. Each such index stays fixed in the resulting small connected strip since the discriminants do not vanish there.

\section*{3. Lemma 2. A finite Gram margin for changes of Nash units}

\textbf{3A. Statement.} The number of active ratios can be smaller than the rational rank. The following table specifies the allowed differences in each coefficient ring.

Let \(F\supset\mathbb R\) be real closed, \(B\) its ring of bounded elements, \(u\) a positive infinitesimal, \(L\) the relative real closure of \(\mathbb R(u)\), and \(B_0=B\cap L\). Use subscripts \(a,b\) for the left and right tensor copies, and \(\delta h=h_b-h_a\). Put
\[
 C_0=B\otimes_{\mathbb R}B,\quad C=B\otimes_{B_0}B,\quad
 \pi:F\otimes_{\mathbb R}F\longrightarrow F\otimes_L F .
\]
We view \(C_0,C\) inside the corresponding tensors of fields. For \(C_0\) this follows by tensoring over a field. For \(C\), the injections \(B\to F\) on either factor stay injective after tensoring with a torsion-free module over the valuation ring \(B_0\), by \href{https://stacks.math.columbia.edu/tag/0539}{Stacks Project, Lemma 15.22.10}. Also \(F\otimes_{B_0}F=F\otimes_L F\), since all nonzero elements of \(B_0\) already act invertibly. Consequently \(\pi C_0=C\) and \(\ker(\pi|_{C_0})\) is generated by \(\delta h,\ h\in B_0\), by the defining balanced relations. In either coefficient ring the map taking products of the two standard parts is called residue. Write \(\mathfrak m\) for its kernel. The ordinary diagonal \(\mu\) multiplies the two tensor factors in the common field.

Use one of the following rows. For the last two rows \(u,w\) are positive infinitesimals with independent values and \(F\) is algebraic over \(\mathbb R(u,w)\). When only radial powers are active, all the nonradial coefficients remain in the indicated larger ring.

\begin{center}\small
\begin{tabular}{p{0.165\linewidth}|p{0.165\linewidth}|p{0.165\linewidth}|p{0.165\linewidth}|p{0.165\linewidth}}
Use & Coefficient ring \(C_*\) & Active ratios \(z\) & Functions \(h\) for (3),(4) & \(D_i\) on these functions \\ \hline
Radial, any rank & \(C_0\) & \(u_b/u_a\) & \(B_0\) & \(u\partial_u\) \\
Angular after the radii are identified & \(C\) & \(w_b/w_a\) & \(B\) & \(w\partial_w\) over \(L\) \\
Two independent directions & \(C_0\) & \((u_b/u_a,w_b/w_a)\) & \(B\) & both logarithmic derivations \\
\end{tabular}\end{center}

Let \(I\) be a nondegenerate rational closed interval in one active dimension or a full rational triangle in two. All exponent sets in the proof are restricted to rational points. Write \(\mathfrak m_B\) for the infinitesimals of \(B\), and \(\mathfrak m_{C_0},\mathfrak m_C\) for the two coefficient residue kernels. For a polytope \(J\) write \(M(J)=\sum_{p\in J} C_*z^p\), meaning finite sums in the ambient tensor of fields. Rational powers of ratios use separate positive roots. Let \(\mathcal S\) be finite sums of squares with roots in \(M(I/2)\). The only potentially unbounded factors which occur in these roots are the displayed ratio powers, whose exponents lie in \(I/2\). There is no requirement that a ratio be bounded in the coefficient ring.

Assume a real rational-exponent polynomial \(P\) supported in \(I\) vanishes to first order inclusive at \(1\) and has the following margin. For any finite list of pairs \(p,q\in I\) there is \(\epsilon>0\) with
\[
 P-\epsilon\sum_{p,q}(z^{p/2}-z^{q/2})^2\in\mathcal S .
 \tag{2}
\]
In particular \(P\in\mathcal S\). Call \(E\) negligible, written \(E\equiv0\), if \(\rho P\pm E\in\mathcal S\) for every real \(\rho>0\). Choose real polynomials \(L_i\) supported in \(I\) having value 0 and logarithmic derivative vector \(e_i\) at \(1\). They exist by solving the affine interpolation system on the vertices. Then for the indicated \(h\), all rational \(p\in I\) satisfy
\[
 z^p(\delta h)^2\equiv0, \tag{3}
\]
\[
 z^p\delta h\equiv\sum_i (D_i h)_a L_i(z). \tag{4}
\]
For
\[
 f=P+\sum_{p\in I}z^p c_p,\qquad c_p\in\mathfrak m,
 \tag{5}
\]
one has \(f-P\equiv0\) under the following tests.

\begin{itemize}
\item In the angular and independent rows, use \(\mu f=0,\ \mu D_{i,b} f=0\) for every active \(i\). In the purely radial subalgebra \(B_0\otimes_{\mathbb R}B_0\) the same ordinary test works.
\item In the radial row with general \(C_0\) coefficients, use \(\pi f=0,\ \pi D_{u,b} f=0\). The derivative can be any extension of \(u\partial_u\) to \(F\) obtained by fixing the rest of a transcendence basis. Differentiate in the field tensor before applying \(\pi\). The first-side version of this test also works.
\end{itemize}

Thus \(f\in\mathcal S\) with a residual margin for any prescribed finite list (2). This lemma asserts the zero-jet part of the radial lifting procedure. The restriction to \(B_0\) in the radial row is essential.

\subsection*{Proof of Lemma 2}

\textbf{3B. Margin inputs.} To make clear the scope, both margin inputs below satisfy (2). In dimension one let the endpoint coefficients be positive and \(P\) positive on \(z>0\) except for an exact double zero at 1. The ratio of any summand of (2) to \(P\) is bounded by the endpoint comparisons and the double zero. After the subtraction, translate by the left endpoint and substitute \(z=X^{2N}\) for a common denominator \(N\). The resulting polynomial is even and nonnegative on the line. It is a sum of two polynomial squares by pairing conjugate roots and splitting the even multiplicities of real roots. The degrees of the roots are at most half the total degree. Substitution back and multiplication by the half endpoint monomial give exactly supports in \(I/2\).

For the triangle input \(P=\sum_j\lambda_j z^{p_j}-z^{\bar p}\), with positive rational vertex weights totaling one and \(\bar p=\sum\lambda_j p_j\), use rational AM--GM. Clear weight denominators by repetitions and pad with copies of the geometric mean to a power of two. Telescoping successive binary arithmetic minus geometric means gives squares of differences of half powers in \(I/2\), since all exponent means lie in \(I\). To reserve a pair \(p,q\), split off equal small rational masses at those points from the vertex masses via their rational barycentric coordinates. AM--GM first pays for moving those masses inward, then averaging the two pays a positive multiple of their difference square, then AM--GM combines all remaining masses to the original mean. For finitely many pairs choose the allocated masses sufficiently small at once. Positive real scalar multiples are harmless.

\textbf{3C. Coefficient algebra.} Every symmetric matrix over \(C_*\) with positive definite residue is a Gram matrix over \(C_*\). For a scalar of positive residue \(s\), write it as \(s+\sum A_a B_b\) after subtracting real residues from factors, so each term has an infinitesimal factor. Choose real bounds \(|A|<e,\ |B|<g\) per term with \(\sum eg<s\). This is possible by infinitesimality of at least one factor. Use
\[
 eg+A_aB_b=\tfrac12(e+A)_a(g+B)_b+\tfrac12(e-A)_a(g-B)_b.
\]
All factors have bounded separate square roots. For a matrix, normalize the residue to the identity by constant congruence. For each off-diagonal entry \(b_{ij}\) use equal small real diagonal allocations \(\gamma>0\) at \(i,j\), resolving this block into the two vectors \(e_i\pm e_j\) with scalar coefficients \((\gamma\pm b_{ij})/2\). The remaining diagonal has positive residue if the allocations were small. The scalar proof applies to each coefficient.

Consequently for \(c\in C_*\) both \(K\pm c\) are coefficient SOS for sufficiently large real \(K\), and for \(c\in\mathfrak m\) every \(K>0\) works. Negligible expressions are a \(C_*\)-module. Addition splits the budget, and multiplication follows by taking half the sum of \((K+c)(\rho P+E)\) and \((K-c)(\rho P-E)\), and then reversing signs. Multiplication by a coefficient square preserves root support in \(I/2\). No closure under multiplication by arbitrary powers of \(z\) is being used.

For \(r\in M(I/2)\), call \(r\) controlled if \(K P-r^2\in\mathcal S\) for some \(K>0\), and small if \(r^2\equiv0\). These two classes are each closed under finite sums and coefficient multiplication. Use \(2r^2+2s^2-(r+s)^2=(r-s)^2\) and the coefficient SOS bounds on \(c^2\). A controlled root multiplied by any element of \(\mathfrak m\) is small. A product of a small root and a controlled root is negligible by
\[
 A r^2+\tfrac1{4A}s^2\pm rs=(\sqrt A\,r\pm s/(2\sqrt A))^2 ,
\]
taking \(r\) small and \(A\) large. The margin controls every difference in (2). All root manipulations here use sums or coefficient multiples of elements already in \(M(I/2)\).

\textbf{3D. Zero first jets in the exponent variable.} In the real vector space of finite exponent polynomials supported in \(I\), the span of the squares in (2) is the kernel of value and logarithmic first derivatives at 1. Each square has these zero jets. In the quotient, monomial symbols satisfy the midpoint identity by expanding the square. On any finite equally subdivided rational segment this forces consecutive symbol differences to be equal. Thus the symbols interpolate affinely for rational barycentric coordinates, reducing every symbol to the vertices. The vertex jet vectors \((1,p_j)\) are independent, proving equality. The representation of any single such polynomial uses finitely many squares. A zero-jet polynomial multiplied by a coefficient in \(\mathfrak m\) is therefore negligible.

\textbf{3E. Monomial calculation of (3).} Let \(m\) be a positive infinitesimal monomial in the relevant variables. Write \(\alpha\) for its vector of active exponents, so \(m_b/m_a=z^\alpha\) in the ambient ring. In the angular row this forgets the exponent of \(u\), since \(u_a=u_b\). If \(\alpha=0\) the difference is zero. Otherwise choose a rational interior point \(c\) of \(I\), and an integer \(N\) large enough that \(c+2\alpha/N\in I\). Put
\[
 t_j=(m^{1-j/N})_a(m^{j/N})_b,\qquad 0\le j<N .
\]
These are products of bounded elements with zero residue even if a component of \(\alpha\) is negative. A finite telescoping identity gives
\[
 z^{c/2}\delta m
 =\sum_{j=0}^{N-1}t_j\left(z^{c/2+\alpha/N}-z^{c/2}\right).
 \tag{G6}
\]
Each root on the right is small and both exponents are in \(I/2\). At any other \(p\in I\) add \((z^{p/2}-z^{c/2})\delta m\), again small since \(\delta m\in\mathfrak m\). This proves (3), including at all boundary exponents.

\textbf{3F. Monomial calculation of (4).} For any \(h\) satisfying (3), factor
\[
 (z^p-z^q)\delta h
 =(z^{p/2}-z^{q/2})(z^{p/2}\delta h+z^{q/2}\delta h).
 \tag{G7}
\]
The first root is controlled, the second small. In particular \(L_i\delta h\equiv0\) since \(L_i(1)=0\). For \(h=m\), it suffices to compute \(z^c\delta m\). It is the sum of \(t_j(z^{c+\alpha/N}-z^c)\). The polynomial
\[
 z^{c+\alpha/N}-z^c-\sum_i(\alpha_i/N)L_i
\]
has zero first jets and is supported in \(I\), by convexity. Its product with \(t_j\) is negligible. To replace \(t_j\) in the remaining linear terms by \(m_a\), use the exact formula
\[
 t_j-m_a=(m^{1-j/N})_a\,\delta(m^{j/N}).
\]
For \(j>0\) this is a bounded coefficient times the difference of another infinitesimal monomial, already covered by (3) and (G7). For \(j=0\) it is zero. Summing the \(N\) contributions gives \(\sum_i\alpha_i m_a L_i\). This is (4). All telescoping was done at the interior point before transferring to a boundary point. In particular no outward exponent step based at a vertex is required.

\textbf{3G. Nash calculation of (3).} Use a common polynomial system \(G(X,W)=0\) as in Lemma 1. Here \(X\) lists positive infinitesimal monomial arguments and \(W\) lists all auxiliary values, including the requested bounded \(h\). In the radial row these must be radial. Write \(x'=\delta X,\ y'=\delta W\), and concatenate them as \(t=(x',y')\). Expanding the actual polynomial difference in the coefficient ring gives
\[
 0=(G_X)_a x'+(G_W)_a y'+\sum_{i,j}T_{ij} t_i t_j .
\]
The \(T_{ij}\) are bounded vectors: each is a finite polynomial in the first-side values and differences. Multiply only by the first-side inverse \((G_W)_a^{-1}\). This yields the exact identity
\[
 y'=A x'+\sum_{i,j}B_{ij}t_i t_j,\qquad
 A=-(G_W)_a^{-1}(G_X)_a .
 \tag{G8}
\]
All entries of \(A,B_{ij}\) belong to \(C_*\). Assign one difference in each quadratic term to the coefficient. This rewrites (G8) as \(y'=A' x'+E y'\), with \(A'-A,E\) of zero residue because every \(t_i\) has zero residue.

For a real \(K\) larger than the squared operator norm of the residue of \(A\), add the zero expression \(2(y')^T[(1-E)y'-A'x']\) to \(K\|x'\|^2-\|y'\|^2\). The resulting coefficient matrix is
\[
 \begin{pmatrix}K I&-(A')^T\\-A'&I-E-E^T\end{pmatrix}.
\]
Its residue is positive definite by the Schur complement. It is Gram over \(C_*\), so multiplying the identity by \(z^p\) gives an SOS with every root \(z^{p/2}\) times a bounded coefficient. Since \(z^{p/2}x'_i\) is small for every argument by (G6), this proves each \(z^{p/2}y'_i\) is small. Explicitly, for the minus sign in the definition of negligible square add that Gram identity and the squares of the other \(y'\) coordinates to \(\rho P-K z^p\|x'\|^2\). The plus sign is automatic. This argument proves (3) without solving a mixed implicit equation in the tensor product.

\textbf{3H. Nash calculation of (4).} Now use (G8) \emph{before} moving differences into coefficients. For each quadratic term
\[
 z^p t_i t_j=(z^{p/2}t_i)(z^{p/2}t_j)
\]
is negligible by (3), with both roots in \(M(I/2)\). Therefore \(z^p y'\equiv A z^p x'\) componentwise. The monomial calculation yields
\[
 z^p y'\equiv \sum_i A(D_i X)_a L_i
 =\sum_i (D_i W)_a L_i .
\]
The equality is the implicit differentiation formula of Lemma 1. In particular the linear coefficient is exactly the derivative on one side. No use of a mixed inverse, or of a negligible expression multiplied by an uncontrolled ratio, occurs here.

\textbf{3I. Consequence (5) for ordinary jets.} In the ordinary tests the coefficient \(c_p\) can be expressed as \(\sum_j (a_{pj})_a(b_{pj})_b\) with all factors in the row's allowed class. Write \(\beta_p=\mu c_p,\ \gamma_{pi}=\mu D_{i,b} c_p\). Then
\[
 c_p=(\beta_p)_a+\sum_j(a_{pj})_a\delta b_{pj}.
\]
Here \((\beta_p)_a\) has zero residue since \(c_p\) does, and \(\gamma_{pi}\) is bounded by Lemma 1. By (4) and the zero-jet span applied to
\(z^p-z^c-\sum_i(p_i-c_i)L_i\), the whole error reduces to
\[
 f-P\equiv
 z^c\sum_p(\beta_p)_a+
 \sum_i L_i\sum_p\big((p_i-c_i)\beta_p+\gamma_{pi}\big)_a .
 \tag{G9}
\]
Here \(c_i\) is a coordinate of the fixed interior exponent \(c\). The scalar coefficients vanish since \(\sum\beta_p=0\) and \(\sum(p_i\beta_p+\gamma_{pi})=0\) by the diagonal hypotheses. Vanishing of the error modulo negligible expressions proves (5). For any finite prescribed reserve, use for example half the budget of \(P\) to absorb the error, leaving the other half for the margin.

\textbf{3J. Consequence (5) for radial jets with transverse coefficients.} With \(r=u_b/u_a,\ L_1=L_1(r)\), choose a rational interior point \(c\) and reduce by the zero-jet span to
\[
 f-P\equiv r^c a+L_1 b,\qquad
 a=\sum_p c_p,\quad b=\sum_p(p-c)c_p.
\]

Use the first-side derivative \(\partial=D_a,\ D=u\partial_u\) with the chosen complementary parameter fixed. Write \(\mathfrak m_{C_0},\mathfrak m_C\) for the two residue kernels. Affine reduction discards terms with both relative jets zero, because each discarded real polynomial vanishes doubly at 1. Assume both jets of the error are zero. Then \(\pi a=0\), so
\[
 a=\sum_i e_i\delta h_i,\qquad h_i\in B_0,\quad e_i\in C_0 .
\]
This is the kernel of balancing over \(B_0\), using the injection of \(C\) into the relative field tensor proved in 3A. Radial (4) gives
\[
 r^c a+L_1 b\equiv L_1 b',\qquad b'=b+\sum_i e_i(Dh_i)_a .
\]
The substitution preserves the two jets \textbf{as equalities} because
\[
 \pi\partial(r^c\delta h_i)=-\pi(Dh_i)_a
   =\pi\partial\big[L_1(Dh_i)_a\big]
\]
and both expressions before differentiation vanish under \(\pi\). This holds after multiplication by any \(e_i\), regardless of boundedness of \(\partial e_i\). The jet of \(L_1 b'\) is \(-\pi b'=0\), hence
\[
 b'=\sum_j f_j\delta k_j,\qquad k_j\in B_0,\quad f_j\in C_0 .
\]
Expand \(L_1\) in differences \(r^p-r^q\) with \(p,q\in I\). Each product with \(\delta k_j\) factors as
\[
 (r^{p/2}-r^{q/2})(r^{p/2}\delta k_j+r^{q/2}\delta k_j).
\]
The first factor is controlled by (2). The two summands of the second have negligible squares by radial (3). This proves negligibility. Neither \(e_i\) nor \(f_j\) is ever used as \(h\) in radial (3) or (4).

For the second-side test both signs reverse in the derivative identities, so the two kernel substitutions give the same result. In particular the argument does not assume that the derivative preserves the bounded coefficient ring in the radial row. This finishes Lemma 2.

\textbf{3K. Remark on the size of the margin.} The positive margin in Lemma 2 depends on the prescribed finite list. Even for a fixed list the optimal endpoint may be lost. In the angular row take \(F\) to be the real closure of \(\mathbb R(u,w)\) ordered by lexicographic monomial values \(v(u)=(1,0),\ v(w)=(0,1)\), with both variables positive. Put \(Z=w_b/w_a,\ I=[0,2]\), and for \(N\ge1\) an integer set
\[
 P=(1-Z)^2,\qquad f=P-(\delta w)^2=(1-w_a^2)P,\qquad
 Q_N=\sum_{i=1}^N(1-Z^{i/(N+1)})^2 .
\]
The error is a zero-residue coefficient at exponent 0, and both ordinary jets vanish. For real \(\eta\ge0\),
\[
 P-\eta Q_N\in\mathcal S\iff\eta\le1/N,\qquad
 f-\eta Q_N\in\mathcal S\iff\eta<1/N .
\]

Indeed, put \(X=Z^{1/(N+1)}\) and \(A_j=\sum_{k=0}^{j-1}X^k\). Each
\[
 P-(1-X^i)^2=(X-1)^2(A_{N+1}-A_i)(A_{N+1}+A_i)
\]
belongs to \(\mathcal S\), since the last two factors have nonnegative coefficients and product of degree at most \(2N\). The roots are real multiples of \(X^{j/2}(X-1)\) with \(Z\)-exponents in \([0,1]\). Averaging gives \(P-Q_N/N\in\mathcal S\), hence all smaller margins for \(P\). For \(\eta<1/N\) use 3C on the first coefficient in
\[
 f-\eta Q_N=(1-N\eta-w_a^2)P+N\eta(P-Q_N/N).
\]
For the converse, evaluate the first side identically and the second by \(u\mapsto u,\ w\mapsto w^{1+3(N+1)}\). This preserves lexicographic comparisons and extends to the real closure fixing \(L\), hence gives an evaluation of the relative tensor in \(F\). Now \(X=w^3\), so \(P,f,Q_N\) have residues \(1,1,N\), excluding \(\eta>1/N\). At equality \(P-Q_N/N\) evaluates to a polynomial divisible by \(w^3\), while \((f-Q_N/N)/w^2\) has residue \(-1\). This excludes the endpoint for \(f\).

\section*{4. Lifting angular sums of squares through two radial jets}

\textbf{4A. Statement.} Use the radial row of Lemma 2 with \(I=[0,n]\), \(n>0\) rational, and \(r=u_b/u_a\). Let \(D=u\partial_u\) fix the other members of a transcendence basis, and let \(\partial=D_a\). Thus \(\partial r=-r\). For \(f\) of form (5) compute the relative jets
\[
 A=\pi f,\qquad J=\pi(\partial f)
\]
in the tensor of fields. If both are zero, 3J proves \(f-P\equiv0\). More generally suppose
\[
 A=\sum_i g_i^2,\qquad J\in\mathfrak m_C(g_1,\ldots,g_N),
 \qquad g_i\in\mathfrak m_C . \tag{6}
\]
Assume the list is finite and each \(g_i\) has a lift \(G_i\in C_0\) with \(\pi(\partial G_i)\in\mathfrak m_C\). Then \(f\) is SOS in the original field tensor, with roots in \(M([0,n/2])\) for the radial row. A root reserved with a positive real factor can be rescaled freely for the ideal in (6).

\textbf{4B. Jet cancellation --- PROVED.} Every \(G_i\) has zero residue because residue factors through \(\pi\). Writing \(J=\sum t_i g_i\) with \(t_i\in\mathfrak m_C\), the residual derivative after subtracting \(\sum G_i^2\) is
\[
 J-2\sum_i g_i\pi(\partial G_i)
 =\sum_i (t_i-2\pi(\partial G_i))g_i .
\]

Put \(s_i=t_i-2\pi(\partial G_i)\in\mathfrak m_C\). Lift \(s_i\) to \(\widetilde s_i\in\mathfrak m_{C_0}\). Choose rational \(e\) with \(0<2e\le n\), and set
\[
 d(r)=\frac{1-r^e}{e},\qquad
 f_0=f-\sum_i G_i^2-d(r)\sum_i\widetilde s_iG_i .
\]
Here \(\pi d=0,\ \pi\partial d=1\). Thus \(\pi f_0=\pi\partial f_0=0\). This calculation takes place before applying \(\pi\), including any derivatives of lifts. All coefficients added to the error in (5) are of zero residue and the exponents stay in \([0,n]\). By 3J, \(f_0-P\equiv0\).

\textbf{4C. Absorption.} By (2), choose \(\epsilon>0\) with \(P/2-\epsilon d^2\) SOS in the specified support. Now
\[
 f=(P/2+f_0-P)+(P/2-\epsilon d^2)
    +\epsilon d^2+\sum_i G_i^2+d\sum_i\widetilde s_iG_i.
\]
The first two parentheses are SOS. On \((d,G_1,\dots,G_N)\) the last three terms have coefficient matrix
\[
 \begin{pmatrix}\epsilon&\widetilde s^t/2\\
 \widetilde s/2&\mathrm{Id}\end{pmatrix}.
\]
Its residue is positive definite. Lemma 2's coefficient calculation supplies the required Gram factorization.

\textbf{4D. Lifts in rational rank two.} For \(F\) algebraic over \(\mathbb R(u,w)\) with independent values, fix \(w\) under \(D\). Then for every \(g\in\mathfrak m_C\) and \textbf{every} \(C_0\)-lift \(G\) of \(g\),
\[
 G\in\mathfrak m_{C_0},\qquad
 \partial G\in\mathfrak m_{C_0},\qquad
 \pi(\partial G)\in\mathfrak m_C . \tag{L}
\]
There is no assertion that \(\pi(\partial G)\) is independent of the lift.

For a nonzero bounded \(x\), Lemma 1 gives
\[
 x=u^\alpha w^\lambda H(U),\qquad
 U_j=u^{p_j}w^{q_j}\in\mathfrak m_B,\qquad H(0)\ne0.
\]
The implicit presentation of \(H\) gives bounded partial derivatives at these arguments. Thus
\[
 Dx=x\left(\alpha+\sum_j p_jU_j\,H_{U_j}(U)/H(U)\right).
\]
When \(x\) is infinitesimal the bracket is bounded. When \(v(x)=0\), independence gives \(\alpha=\lambda=0\), and the bracket is infinitesimal. Also \(D0=0\). Hence \(D(B)\subset\mathfrak m_B\). Write \(G=\sum_\nu x_{\nu,a}y_{\nu,b}\) with \(x_\nu,y_\nu\in B\), possible by the definition of a lift in \(C_0\). The residue of \(G\) equals that of \(\pi G\), and
\[
 \partial G=\sum_\nu(Dx_\nu)_a y_{\nu,b}
\]
has zero residue. This proves (L). For instance \(\delta u\) lifts zero and \(\pi\partial(\delta u)=-u\), explaining why we do not differentiate on the quotient.

\textbf{4E. Weighted angular roots.} Write \(Z=w_b/w_a\) over \(L\), let \(I\) now denote the angular interval, and let \(B_*\) be a separate positive monomial in the relative field tensor. For any angular Gram root before weighting, the margin proof gives a finite sum \(\sum_{i\in I/2}Z^i c_i\) with \(c_i\in C\). Suppose the monomial bounds take the form
\[
 B_* Z^{2i}=x_{i,a}y_{i,b},\qquad
 x_i,y_i\in B_{\ge0},\quad \operatorname{st}(x_i y_i)=0 .
\]
These are monomial factorizations obtained by moving a rational power of \(u\) between sides in the relative tensor. The same choice with exponents halved gives \(\sqrt{B_*}Z^i=(\sqrt{x_i})_a(\sqrt{y_i})_b\). This equality uses positive powers of separate monomials throughout. It needs no inference about square roots of mixed tensors. For any lifts \(\widetilde c_i\in C_0\),
\[
 G=\sum_i (\sqrt{x_i})_a(\sqrt{y_i})_b\,\widetilde c_i
\]
is a bounded lift with zero residue. The full root is lifted \textbf{after} this factoring. Lifting a bare negative ratio power as a bounded coefficient would be invalid.

\textbf{4F. Separate square roots.} Keep the independent values and the derivation of 4D. The positive-residue construction in Lemma 2 also stays in these rings. For a scalar coefficient of positive residue, separate out its real residue and express each remaining summand as \(x_a y_b\) with at least one infinitesimal factor. Choose real bounds \(e>|x|,\ d>|y|\) with the sum of all \(ed\)'s below that residue. The factors used in the squares are
\[
 2^{-1/2}(\sqrt{e\pm x})_a(\sqrt{d\pm y})_b
\]
and a real square root for the leftover constant. The bounds may be chosen with strictly positive residue for both signs. In particular
\[
 D\sqrt{e\pm x}=\frac{\pm Dx}{2\sqrt{e\pm x}}\in\mathfrak m_B.
\]
The matrix construction uses constant congruences, the vectors \(e_i\pm e_j\), and the same scalar construction. Products and sums give bounded representatives. For a positive infinitesimal \(x\) arising from another weight there is no need to assume \(1/\sqrt{x}\) bounded. Either apply \(D(B)\subset\mathfrak m_B\) to \(\sqrt{x}\) itself, or use \(D\sqrt{x}=\frac12\sqrt{x}\,Dx/x\) and the bounded logarithmic derivative above.

\section*{5. Leading terms of the contact tensor}

\textbf{5A. Field and valuation.} From now on use \(\mathbb F\) for the field in (1), and reserve \(F\) for a graph height. Use the valuation, rings and residue conventions of $\S$$\S$2--4. The value group is divisible, since positive elements have roots of every order. Its rational dimension is at most two, since independent values give algebraically independent representatives. It is nontrivial, since a bounded nonreal element differs from its standard part by a nonzero infinitesimal, and an unbounded one has infinitesimal inverse. For any positive infinitesimal \(u\) normalize \(v(u)=1\). Rational rank one gives precisely \(\mathbb Q\). An archimedean group with an irrational value \textbf{ratio} has ordered rank one and rational rank two here. In rank two we choose a positive infinitesimal \(w\) with value rationally independent of \(v(u)\). Positive separate factors and their inverses are squares in the absolute field tensor. All separate normalizations below can therefore be undone.

\textbf{5B. Four products --- PROVED.} In the situation at the end of $\S$1, write the slack as a sum of four separate products in the two real vector spaces of affine coordinates of our generic point and its dual. Those spaces each have dimension four by positive curvature and genericity. Each has a basis with distinct values, by canceling leading real residues in a finite-dimensional filtered space. The bases can be adapted simultaneously to the nondegenerate slack pairing. For example start with ordered bases of distinct increasing value, and in the coefficient matrix use the leftmost nonzero entry of the top row to clear its row and column. The operations add higher-value basis functions to lower-value ones, preserving their values. Continue on the remaining rows and columns.

Select the products of least \textbf{total} value, adding the two values in the same group. Write the leading factors of a least product as real constants times positive monomials using Lemma 1 or 2H. Divide by the two monomials of one reference product, one on each side. In the other least products the changes in the two exponent vectors are opposite, since their total values coincide. The leading expression is then
\[
 P(z)=\sum c_i z^{p_i},
\]
where \(p_i\) are the distinct second-side value vectors relative to a reference, in rational coordinates for the group, and the \(c_i\) are nonzero real leading coefficients. In one variable \(z\) denotes the ratio of the two radial copies here, distinct from the strip coordinate in (7). We take the first side to be the normal. The diagonal gives \(P(1)=0\) because the reference product has least total value, so all higher products have zero residue after multiplication of the two sides.

\textbf{5C. Positive scalings.} In rational rank two, \(P(z)\ge0\) for all positive real scaling vectors. Indeed multiplying the two positive transcendence generators on the second side by arbitrary positive real constants preserves the ordering on their rational function field by independence of values. Extend to the real closure and apply slack nonnegativity. The unit residues are unchanged.

In rational rank one start with any positive infinitesimal \(u_0\), complete it to a transcendence basis with a coordinate \(Y\), and use 2H with \(u=u_0\). For the finite list of contact functions and any prescribed nonzero algebraic derivatives this gives
\[
 Y=\phi(u)+u^\lambda z,\qquad \phi\in L,\quad \lambda\in\mathbb Q,\qquad
 z\ \text{infinitesimal},\qquad \lambda>v(Y) . \tag{7}
\]
Include 0 among the comparison roots and include the coefficient, discriminant and sign data selecting the contact, the individual root indices and the signs of normalization factors. Each function is a rational power of \(u\) times a Nash unit in \(u^{1/N},z\). At fixed \(z\), scaling \(u\) by any positive real constant preserves all these finite tests and the unit residues. Taking the residue of the normalized slack against the rescaled contact gives \(P\ge0\) on the positive axis. This argument requires no assertion about scaling preserving the entire type in rational rank one. Once the interior coordinate is chosen, repeat the strip preparation using that coordinate.

\textbf{5D. Two-dimensional support.} By 5B--5C, \(P\) has a minimum at 1. Its value and logarithmic first derivatives give
\[
 \sum_i c_i=0,\qquad \sum_i c_i p_i=0 .
\]
Distinct exponents and nonzero coefficients therefore require at least three terms. For two-dimensional support every vertex coefficient is positive by scaling in an exposing direction. A bare triangle and a quadrilateral are both impossible since all their coefficients would be positive. Thus there are three vertices and a fourth point with negative coefficient. The two equations express this fourth point as a barycenter of the vertices with strictly positive weights. A point on an edge would require zero weight on the opposite vertex. Hence the fourth point is strictly interior. The weights are rational by the exponent coordinates. Thus, writing \(p_1,p_2,p_3\) for the vertices, there are \(c>0,\ \lambda_i\in\mathbb Q_{>0},\ \sum\lambda_i=1\) with
\[
 P(z)=c\left(\sum_{i=1}^3\lambda_i z^{p_i}
           -z^{\sum_i\lambda_i p_i}\right).
\]
All four terms are leading, so after separate monomial normalization the actual slack has form (5), with the triangle margin and zero ordinary diagonal jets by tangency. Indeed the slack and its first derivatives along the contact locus vanish when the point and normal match, and multiplying by a separate normalization preserves these vanishings. The two-independent-directions row of Lemma 2 proves SOS.

\textbf{5E. Collinear support.} In the remaining case normalize the primal coordinate of the left endpoint to 1 and the normal coefficient of the right endpoint to 1, choosing the signs so this costs only positive separate factors. Write \(\xi_b>0\) and \(\alpha_a>0\) for these two coordinates before division, with signs so chosen. The slack \(S\) in (8) is the original slack divided by \(\alpha_a\xi_b\). The endpoint coefficients are positive by scaling toward the two ends of the line. Orient the line so the second-side values increase from left to right. All differences of leading values are rational multiples of the difference from the left endpoint to the chosen interior point. Choose one interior coordinate \(X>0\), and set \(u=X\). The exponent scale makes \(v(u)=1\). The slack and incidence now read
\[
 S=H_a+F_b-p_a X_b-q_a Y_b,\qquad H=Xp+Yq-F,\qquad dF=p\,dX+q\,dY .
 \tag{8}
\]
Here \(F\) denotes the graph height. These are projective coordinates of the two surfaces. The graph is regular since its height has nonzero normal coefficient. The differential form \(dp\,dX+dq\,dY\) is positive definite at the generic element. This follows by differentiating the scaled slack at contact, since the scaling is positive and value and first derivatives vanish. The invertible projective change of coordinates is a local diffeomorphism. In particular the base coordinates are algebraically independent.

For a rational \(n>1\), \(H,F\) have value \(n\), \(p\) value \(n-1\), and \(v(qY)\ge n\). At equality the fourth product is leading. By the dichotomy in 5D we are on a rational line in exponent space, and distinct values keep the fourth point off both endpoints. Thus \(\theta=v(Y)\) is a rational multiple of \(v(X)=1\) strictly between \(0\) and \(n\), and so is \(\beta=v(q)=n-\theta\), as used in 7D.1. All four primal values and all four normal values remain distinct within each list. The leading form of \(S/u_a^n\) is a polynomial \(P(r)\) on \([0,n]\) in rational powers, \(r=u_b/u_a\). It has positive endpoints, an exact double zero at 1, and no other positive roots. Indeed a nonzero polynomial with at most four monomials has at most three positive roots with multiplicity, by Rolle's theorem after stripping the lowest power. Nonnegativity supplies even multiplicities. Thus 3B supplies the radial margin.

\section*{6. The fourth term outside the radial interval}

\textbf{6A. Splits.} Call the fourth term directly admissible if \(0\le j\le n\) rational exists with \(v(Y)\ge j,\ v(q)\ge n-j\). The exact expression with \(r=u_b/u_a\) is
\[
 \frac{S}{u_a^n}=
 (H/u^n)_a+r^n(F/u^n)_b-r(p/u^{n-1})_a
 -r^j(q/u^{n-j})_a(Y/u^j)_b .
\]
All coefficients are bounded, and the last has zero residue if \(v(qY)>n\). Subtracting their real residues gives form (5) with principal polynomial \(P\). An unrestricted split satisfies the two valuation inequalities but allows \(j\) anywhere in \(\mathbb Q\). We require a correction when there is no directly admissible split.

\textbf{6B. Sign.} If \(v(Y)<0\) or \(v(q)<0\), then \(W=-q_aY_b\) is a product of positive separate factors after moving a sign between the sides. To see this, impose membership in the respective contact patches defined over \(\mathbb R\), the generic signs of \(Y_b,q_a\), and \(\xi_b>0,\ \alpha_a>0\) from 5E. Also impose a common real bound \(C\ge1\) on the absolute values of \(H_a,p_a,F_b,X_b\), possible by 5E. These conditions ensure that the normalized slack is nonnegative for every such real pair and that the other three terms together have absolute value at most \(2C+C^2\).

If \(v(Y)<0\), fix a real normal on its patch satisfying its conditions, in particular \(q_a\ne0\) with the generic sign. For each real \(N>0\), transfer the point-side conditions together with \(|Y_b|>N\). They hold at the generic point, so a real point exists. If \(v(q)<0\), instead fix a real point with \(Y_b\ne0\) of the generic sign and transfer the normal-side conditions with \(|q_a|>N\). In each case the fixed element exists by the same transfer without the large lower bound. The two sides can be chosen independently since the original polar inequality holds for every pair. If the signs made \(W\) negative, we could choose \(N\) large enough that \(W<-(2C+C^2)\) on the real pair, contradicting nonnegativity of the normalized slack in (8).

\textbf{6C. Shifting a split.} If a rational split \(j\) exists without the interval restriction, with \(j\notin[0,n]\), subtract the following SOS from \(S\), writing \(W=-q_aY_b>0\) as a separate product.
\[
 W\left[1-\frac{t}{t-s}r^s+\frac{s}{t-s}r^t\right].
 \tag{9}
\]
Here we apply (9) only when there is no split inside the interval. Choose \(s,t\) rational with the same sign, \(0<|s|<|t|\), and \(j+s,j+t\in(0,n)\). The bracket is SOS by 3B. It is \(t/(t-s)\) times the weighted arithmetic minus geometric mean of \(1,r^t\) with weights \(1-s/t,s/t\). The two terms left from \(W\) now fit the interval with zero-residue coefficients. This subtraction changes neither relative radial jet, since the bracket vanishes to second order at 1.

\textbf{6D. Absence of a rational split.} If there is \textbf{no} rational split even without the interval, the rational rank is two. There are precisely two possibilities for positive \(u,w\) with independent values, upon choosing the second generator appropriately.
\begin{itemize}
\item \(v(w)>0\) is smaller than every positive rational, and \(Y,q\) have leading monomials \(u^a w^m,u^b w^k\) up to constants, with \(a+b=n\).
\item \(v(w)\) is larger than every rational, with the same leading notation and arbitrary \(a,b\).
\end{itemize}

In both cases \(m,k\) have opposite signs and \(h=m+k\ge0\). Indeed failure means the interval \([n-v(q),v(Y)]\) of positive length has no rational. If its endpoints are finite they have the same rational cut and lie strictly on the same side of that rational, or have the same irrational cut. The irrational case is impossible since a nonzero rational combination of a generator of irrational cut and 1 cannot be infinitesimal. For a rational cut subtract its rational part from the second value and orient positively. For infinite endpoints orient the infinite generator positively. In the finite rational-cut case \(a+b=n\), so the strict gap gives \(h>0\). In the infinite case it only gives \(h\ge0\).

\textbf{6E. Excluding cancellation of the angular exponents.} Put \(T=w\partial_w\) at fixed \(u=X\). The identity \(TF=q\,TY\) follows from (8). With \(Y\sim c u^a w^m,\ q\sim d u^b w^k\) and \(m\ne0\), its right-hand side has nonzero leading coefficient \(cdm\) at \(u^{a+b}w^{m+k}\) by Lemma 1(B). If \(m+k=0\), this would be a nonzero pure radial leading term of a \(T\)-derivative. By Lemma 1(C) and (B), subtracting the radial part of \(F\) leaves a first transverse monomial with nonzero \(w\)-exponent, which persists under \(T\). This contradiction proves \(h>0\) also in the infinite case.

\textbf{6F. Positivity of the offending product.} In the small-value case the sign of \(W\) must again be positive. Hold \(u_a=u_b\) and take the two separate realizations of \(w\) to be powers \(w,w^N\), or in the reverse order, making \(w_a^k w_b^m\) unbounded. These preserve the field ordering on the base and extend to its real closure. All other terms divided by \(u^n\) are bounded. In the large-value case one original value is negative, which was handled above. The required correction for no rational split is given in $\S$9.

\section*{7. The curvature test and the two jets}

\textbf{7A. Curvature --- PROVED.} Keep \(X=u\) for now. In rational rank two fix \(w\) before the following computations. The rank in this section is rational rank. If the cut of \(v(w)\) among the rationals is finite and rational, replace \(w\) by \(w/u^c\) with \(c\) the cut and invert if necessary, so that \(v(w)\) is positive and smaller than every positive rational. For an infinite cut take \(v(w)>0\) infinite. These replacements keep independence. Repeat this convention if the radial parameter changes.

Write \(E=u^n\), use \(D=u\partial_u\) keeping \(w\) fixed in rational rank two or \(z\) of (7) fixed in rational rank one. Let
\[
 M=\left.\frac{\partial q}{\partial Y}\right|_X>0,\qquad
 R=(DX)(Dp)+(DY)(Dq),\qquad \kappa=P''(1)>0.
\]
Then
\[
 R/E\sim\kappa,\qquad
 0\le \frac{(Dq)^2}{EM}\le R/E .
 \tag{10}
\]
For the first assertion differentiate (8) twice on the second side only and restrict to the diagonal. The result is \(R\) by tangency. The logarithmic differentiations preserve leading monomial calculations by $\S$$\S$2 and 5 (include all the contact functions in (7)). Nonleading products stay negligible relative to \(E\) on the diagonal, even if unbalanced separately. The second assertion is the Gram determinant inequality for the tangent vectors \(D,\partial_Y\), whose mixed entry is \(Dq\). Writing the graph Hessian as \(\left(\begin{smallmatrix}A_0&B_0'\\B_0'&M\end{smallmatrix}\right)\), one has \(Dq=B_0'X+M DY\) and at fixed \(q\) one has \(dY/dX=-B_0'/M\). Completing the square gives
\[
 R-(Dq)^2/M=X^2\left.\frac{\partial p}{\partial X}\right|_q .
 \tag{11}
\]

\textbf{7B. Transverse orders.} In rank two write
\[
 Y=\phi+Y_1,\quad q=\psi+q_1,\qquad
 Y_1\sim c u^a w^m,\quad q_1\sim d u^b w^k
 \tag{12}
\]
using Lemma 1(C), with \(\phi,\psi\in L\) and \(c,d\) nonzero real. The letters \(a,b\) in exponents are rational numbers, while subscripts \(a,b\) signify tensor sides. We choose \(\phi,\psi\) zero if the leading term already has nonzero \(w\)-exponent. Here \(m,k\ne0\) since \(M>0\) and \(X,Y\) are independent, and \(M\sim (dk/cm) u^{b-a} w^{k-m}\). Also
\[
 v(Y_1 q_1)>n .
 \tag{13}
\]
Indeed this holds before subtracting radial terms if the fourth product is not leading. In the equality case both leading factors are pure radial powers and both decrease in magnitude after subtraction.

In rank one use (7) with \(\rho=u^\lambda\), \(\phi\) as there, \(\psi=q(u,\phi)\), \(Y_1=\rho z,\ q_1=q-\psi\). Arrange that \(M=u^\mu U(u^{1/N},z)\) with \(U(0,0)=M_0>0\). Then
\[
 q_1=u^\mu\rho z\,V(u^{1/N},z),\qquad V(0,0)=M_0,\qquad
 u^\mu\rho^2/E\text{ is infinitesimal}.
 \tag{14}
\]
Indeed \(q\) is its leading \(u\)-power times a unit across the strip. Taylor expansion in \(z\) gives the displayed quotient with a Nash unit by differentiation (division by \(z\) is removable). In particular \(\mu+\lambda\ge v(q)\), and \(\lambda>v(Y)\).

\textbf{7C. The mixed proportion.} Let \(\sigma\) be the residue of \((Dq)^2/(EM)\). In either rank the contribution of \(Dq_1\) divided by \(\sqrt{EM}\) is infinitesimal by (13) or (14). If \(\sigma>0\), then \(\psi\sim s u^\beta\) with \(\beta\ne0\) since the value of \(q\) differs from 0. In rank two, necessarily \(k=m\) and \(2\beta=n+b-a\) by independent values. In rank one \(2\beta=n+\mu\). Explicitly in rank two, \((Dq_1)^2/(EM)\) is a bounded multiple of \(u^{a+b-n}w^{m+k}\), since the logarithmic derivative of the unit is bounded. In rank one \(D\) fixes \(z\) and the same quotient is a bounded multiple of \(u^\mu\rho^2 z^2/E\). These estimates also apply if a leading radial derivative coefficient vanishes.

\subsection*{7D. The equality case}

\textbf{7D.1. Input.} Suppose \(\sigma=\kappa\). Return to the original slack (8) before subtracting (9). Any such preliminary correction had both relative jets zero, so the test can be run on the original data. Denote \(v(Y)=\theta,\ v(q)=\beta\), in units of \(v(X)=1\). The two lists in $\S$5 and the fourth-product test are
\[
 (0,1,\theta,n),\qquad (0,n-1,\beta,n),\qquad
 \theta+\beta\ge n .
\]
Within each list the entries are distinct. At equality of the last inequality, \(\theta,\beta\) are rational and strictly interior to \([0,n]\).

Since \(\kappa>0\), \(\sigma=\kappa\) implies \(q\sim s u^\beta\) with real \(s\ne0\) and rational \(\beta\ne0\). In rational rank one this follows from the group and the second list. In rational rank two, the bound on \(Dq_1/\sqrt{EM}\) in 7C excludes \(q_1=q\), so the leading term of \(q\) is radial. In particular the no-split case cannot occur.

\textbf{7D.2. Dual coordinates and leading terms.}

Set
\[
 (X',Y',F',p',q',H')=(q,p,H,Y,X,F),\qquad
 u'=(q/s)^{1/\beta},\quad E'=(u')^n .
\]
Here \(q/s>0,\ u'/u\) has residue 1, and \(X'=s(u')^\beta\) even if \(\beta<0\). The new slack is precisely the transpose \(S'=S_{ba}\). The field tensor flip is an algebra isomorphism preserving SOS. The identity \(dH=Y\,dq+X\,dp\) supplies tangency. If \(K\) is the original positive definite graph Hessian and \(P_0\) interchanges two coordinates, the new Hessian is \(P_0 K^{-1}P_0^t>0\). Indeed the change from \((X,Y)\) to \((q,p)\) has Jacobian \(P_0 K\), and \((p',q')=(Y,X)\). Independence of \(dq,dp\) proves algebraic independence in characteristic zero. The same holds for \(u',Y'\) by \(dX'/du'=\beta X'/u'\ne0\). These computations hold in the algebraic function field and on the regular local graph by the inverse function theorem.

The new lists, in the orders \((1,X',Y',F')\) and \((1,p',q',H')\), are
\[
 (0,\beta,n-1,n),\qquad(0,\theta,1,n).
\]
They are exactly the old lists up to interchange and permutation. The interior leading product is now \(q'Y'\), of total value \(n\). The other product \(p'X'\) has total value \(\theta+\beta\). Thus the normalization \(X=u\) used to \emph{select} an interior product in $\S$5 is not repeated. The sufficient hypotheses thereafter are a radial \(X'\) with nonzero derivative, an interior leading product, and the indicated splits. In particular one must use \(D'X'=\beta X'\).

To compute the new principal polynomial, a leading product with original second exponent \(e\) had first exponent \(n-e\). Its coefficient is unchanged upon transposition since \(u'/u\) has residue 1. Its new second exponent is \(n-e\). Therefore
\[
 P^\vee(r')=(r')^n P(1/r'),\quad r'=u'_b/u'_a,\qquad
 (P^\vee)''(1)=P''(1)=\kappa .
\]
This follows by differentiating using \(P(1)=P'(1)=0\). Endpoint positivity and absence of other positive zeros persist.

\textbf{7D.3. Every split and correction.}

The term \(-q'_aY'_b/(u'_a)^n\) uses exponent \(n-1\), with coefficient
\(-[X/u']_a[p/(u')^{n-1}]_b\) a bounded unit. The endpoint terms use \(0,n\) and bounded units. For \(W'=-p'_a X'_b=-Y_a q_b\),
\[
 W'/(u'_a)^n=-s\left(Y/(u')^{n-\beta}\right)_a (r')^\beta . \tag{S}
\]
The coefficient is bounded by \(\theta+\beta\ge n\). If \(0\le\beta\le n\) this suffices. If \(\beta>n,\ \theta\ge0\), split at \(n\) using \(-Y_a(q/(u')^n)_b\). Otherwise either \(\beta<0\) or \(\theta<0\), and the total value is strictly above \(n\).

In that last case \(W'>0\) as a separate product. Indeed, fix a real contact of the other side with prescribed signs and nonzero partner coordinate. Real contacts of the unbounded side exist with arbitrarily large magnitude of the offending coordinate, its prescribed sign, and a common bound on the remaining coordinates occurring in the other three products. These finite conditions follow by transfer from the original type, including positivity of the normalization factors. The contacts on the two sides can be chosen independently because support nonnegativity holds for every pair. A negative product would contradict this for sufficiently large magnitude.

Take \(e_1=n/3,e_2=2n/3\) for \(\beta<0\) and interchange them for \(\beta>n\). Then \(d_i=e_i-\beta\) have like signs and \(0<|d_1|<|d_2|\). Subtract
\[
 W'\left[1-\frac{d_2}{d_2-d_1}(r')^{d_1}
             +\frac{d_1}{d_2-d_1}(r')^{d_2}\right]
\]
by rational AM--GM as in (9). Each remaining term in (S) has its old zero-residue coefficient times a real scalar, with exponent \(e_i\). The bracket and its first derivative vanish at 1. Thus neither relative jet changes. This exhausts the possible splits.

\textbf{7D.4. New angular field and curvature.}

Build \(L', B_0', C',\pi'\) from \(u'\) afresh. There is no need to identify the old and new relative tensors. The two angular functions satisfy
\[
 Y'=p\sim c'(u')^{n-1},\qquad q'=X\sim u',\qquad c'\ne0.
\]

\begin{itemize}
\item In rational rank two \(v(u')=1\), so the old \(w\) still has independent value in the same cut convention. Use Lemma 1 with \((u',w)\), including all six functions and \(M'\). At fixed \(u'\), \(T'Y'\ne0\) by independence, and \(T'q'=M'T'Y'\ne0\). In (C) subtract the preceding radial terms, including the displayed leading terms. Thus \(v(Y'_1)>n-1,\ v(q'_1)>1\), which gives (13). The split \(n-1\) persists after the subtractions.
\item In rational rank one take a fresh strip \(Y'=\phi'+(u')^{\lambda'}z'\) by 2H, including \(q'\) and \(M'\), with \(\lambda'>n-1\). Write \(M'=(u')^{\mu'}U'\) with positive unit. Since \(q'\) is \(u'\) times a Nash unit and \(\partial_{z'}q'=(u')^{\lambda'}M'\), we have \(\lambda'+\mu'\ge1\). Therefore \(2\lambda'+\mu'>n\). Subtract the value of \(q'\) at \(z'=0\) and factor out \(z'\) by Taylor expansion to get (14).
\end{itemize}

Let \(\Delta=(\partial p/\partial X)_q>0\). The inverse Hessian formula gives \(M'=1/\Delta\). Both preparations give \(\operatorname{st}(D'q'/X)=1\), where \(D'=u'\partial_{u'}\) fixes the new angular parameter. Thus
\[
 \sigma'=\operatorname{st}\left[
   (D'q'/X)^2\frac{E}{E'}\frac{X^2\Delta}{E}\right]
 =\kappa-\sigma=0
\]
by (10)--(11) in the original chart. In particular the test cannot force another switch. Independently, differentiating twice on the second side in the new chart gives the leading coefficient \((P^\vee)''(1)\) because \(X'=s(u')^\beta\) is an exact power and every prepared unit has zero-residue first and second logarithmic derivatives. Finally \(D'H'=X'D'p'+Y'D'q'\) and \(\pi'(X'_a-X'_b)=0\) give
\[
 A'=(F'_b-F'_a-q'_a\delta Y')/E',\qquad
 J'=-nA'-(D'q')_a\delta Y'/E'.
\]
These are the jet formulas used in $\S$8 or $\S$10. No step requires \(X'=u'\).

\textbf{7E. Relative jets.} Drop primes if a switch was made. In the current chart \(X\) is a function of \(u\) alone and we have

\[
 0\le \sigma<\kappa .
 \tag{15}
\]

For \(f=S/u_a^n\), before any correction, (8) gives
\[
 A=\frac{F_b-F_a-q_a(Y_b-Y_a)}{E},\qquad
 J=-nA-\frac{(Dq)_a}{E}(Y_b-Y_a)
 \tag{16}
\]
since \(DH=X\,Dp+Y\,Dq\) and \(X_a=X_b\) after identifying \(u_a=u_b\). A correction (9) preserves these formulas. The no-split correction will be explicitly differentiated. Since the generators of a square presentation of \(A\) below have zero residue, the term \(-nA\) belongs to the small ideal in (6).

\textbf{7F. Mixed-square variant of $\S$4.} Assume \(0<\sigma<\kappa\) and that the radial expression has form (5). Suppose there is a finite list of roots \(g_i\in\mathfrak m_C\) including \(g\), with ideal \(\mathcal I\) in \(C\), and constants \(c_*>0,t_*\in\mathbb R\) with \(t_*^2/(4c_*)=\sigma/2\), such that for every \(0<c'<c_*\)
\[
 A=c'g^2+\epsilon\sum_i g_i^2+\sum_j h_j^2,\quad
 J\equiv t_*g\pmod{\mathfrak m_C\mathcal I}
 \tag{17}
\]
for some real \(\epsilon>0\), \(h_j\in\mathfrak m_C\). Require all these roots to have lifts as in 4A. Choose \(c'\) close enough to \(c_*\) that \(t_*^2/(4c')<\kappa/2\). The real interval SOS from 3B gives \(P=\sum_i d_i(r)^2\) with supports in \([0,n/2]\). Each \(d_i(1)=0\) and \(\sum_i d_i'(1)^2=\kappa/2\). Rotate this vector of polynomials in the derivative direction and rescale to obtain \(d_0(1)=0,\ -d_0'(1)=1\) and
\[
 P-(\kappa/2)d_0^2\quad\text{SOS with the same support bound}.
\]
For a lift \(G\) of \(g\) subtract
\[
 \left(\sqrt{c'}G+\frac{t_*}{2\sqrt{c'}}d_0(r)\right)^2 .
\]
The principal polynomial becomes \(P-t_*^2d_0^2/(4c')\), which retains a positive fraction of the full margin by the strict inequality. The remaining changes to (5) have zero-residue coefficients. The subtracted square has jets \(c'g^2,\ 2c'g\pi(\partial G)+t_*g\), since \(\pi\partial d_0=1\). The remaining jet belongs to \(\mathfrak m_C\mathcal I\), and all the generators remain available in the residual square presentation by (17). Apply 4A and add the square back.

\section*{8. The angular certificate in rational rank two}

\textbf{8A. Angular principal part --- PROVED.} Let \(Z=w_b/w_a\) in \(\mathbb F\otimes_L \mathbb F\), and use (12). The letters \(a,b\) in exponents denote the rational numbers in (12). As subscripts they label tensor factors. In $\S$8 no sign is assumed for \(m,k\) or their sum \(h\). In particular \(h<0\) and opposite signs of \(m,k\) are allowed when there is a split. The special sign restrictions proved in 6D--6E concern the case without a rational split treated in $\S$9. Put
\[
 h=m+k,\qquad B_* = u^{a+b-n} w_a^h .
\]
Apply \(T=w\partial_w\) to \(F-\psi Y_1\). The result is \(q_1 T Y_1\). By Lemma 1(C) and (B) the leading term of a nonzero \(T\)-derivative cannot be a pure \(u\)-power. Thus \(h\ne0\), and there is \(F_0\in L\) such that for \(F_1=F-\psi Y_1-F_0\) we have
\[
 F_1\sim cd(m/h)u^{a+b}w^h,\qquad q_1Y_1-F_1\sim cd(k/h)u^{a+b}w^h.
\]
Using these two quantities in (16) shows that \(A/B_*\) has form (5) in the angular row of Lemma 2, with principal polynomial
\[
 P_1(Z)=cd\big[(m/h)Z^h+k/h-Z^m\big],
 \qquad I=\operatorname{conv}\{0,h,m\}.
 \tag{18}
\]
Indeed the expression before normalization is \(F_{1,b}+(q_1Y_1-F_1)_a-q_{1,a}Y_{1,b}\), divided by \(E\). The normalized coefficients are bounded products, and value and first derivative vanish on the angular diagonal by tangency. The polynomial has an exact double zero with second derivative \(cd\,mk>0\) by \(M>0\). Three terms allow no further positive roots, so both endpoint coefficients are positive.

Write \(Y_1=c u^a w^m V,\ q_1=d u^b w^k Q\) with \(V,Q\) of residue 1. With \(U=F_1/(u^{a+b}w^h)\) and \(U'=(q_1Y_1-F_1)/(u^{a+b}w^h)\), the exact expression is
\[
 A/B_* = U_b Z^h+U'_a-cd\,Q_a V_b Z^m .
\]
Here and below division by the separate monomial \(B_*\) is in the relative field tensor. In these calculations the angular diagonal is multiplication \(\mu\), and the angular derivative is on the second side at fixed \(u\).

\textbf{8B. Bounds in the relative tensor.} First suppose the original \(Y,q\) admit a rational split \emph{without} the interval restriction. This includes the case (9) and the angular variables after a switch. For every rational \(j\in I\),
\[
 B_* Z^j\in\mathfrak m_C
 \tag{19}
\]
as a product of separate nonnegative bounded factors. At \(0,h\) this follows from (13). At \(m\) use the unrestricted rational split \(j_0\) of \(Y,q\). It still works for \(Y_1,q_1\) because subtracting the radial parts did not lower either value. Explicitly,
\[
 B_* Z^m=(u^{b+j_0-n}w^k)_a(u^{a-j_0}w^m)_b .
\]
The valuations are \(v(q_1)+j_0-n\) and \(v(Y_1)-j_0\), both nonnegative, with strictly positive sum. At intermediate exponents interpolate by rational geometric means. In particular \(\sqrt{B_*} M(I/2)\subset\mathfrak m_C\). Apply the angular row of Lemma 2 to the full expression in 8A with principal polynomial (18) and multiply its roots by \(\sqrt{B_*}\). We obtain \(A\) as a sum of squares with a reserve up to positive real factors for any finite list of roots of the forms
\[
 \sqrt{B_*}(Z^i-Z^j),\qquad
 \sqrt{B_*}Z^i\delta l,\qquad i,j\in I/2,\quad l\in B .
 \tag{20}
\]
Exponents used throughout are rational. Each weighted root has the bounded lift of 4E with property (L). For a prescribed finite list, allocate part of the margin to (2) of Lemma 2 and use (3) there for the differences of bounded functions.

\textbf{8C. First-order ideal test.} Here is a useful first-order membership test for the ideal of those roots. Let \(G_0\) be a separate nonzero monomial, so its diagonal value is nonzero. Suppose a tensor
\[
 V=G_0\sum_{p\in J_0}Z^p c_p,\quad c_p\in C,
\]
has zero diagonal, and \(J_0\subset I/2+D_0\) for rational intervals, with \(G_0 Z^s/\sqrt{B_*}\in\mathfrak m_C\) for the rational \(s\in D_0\). Then \(V\) lies in \(\mathfrak m_C\) times the ideal of a finite list (20). To prove this, fix a reference exponent in \(J_0\), subtract its monomial from every term, and write the remaining coefficient sum with zero diagonal as a sum of multiples of \(\delta l\), since the kernel of multiplication \(C\to B\) is generated by those differences. For a monomial difference, subdivide its exponent segment into finitely many rational pieces each contained in a translate of \(I/2\) by a rational point of \(D_0\). This is possible also at the endpoints, since \(I/2\) has positive length. Each piece factors as asserted. Indeed if \(p,q\in I/2+s\) then
\[
 G_0(Z^p-Z^q)
   =(G_0Z^s/\sqrt{B_*})\sqrt{B_*}(Z^{p-s}-Z^{q-s}).
\]
For a remaining term \(G_0 Z^p\delta l\) use the same split with the second type of root in (20). A finite chain of translates can be obtained by subdividing \(D_0\) into rational steps no larger than the length of \(I/2\).

\textbf{8D. Vanishing mixed proportion.} Assume \(\sigma=0\). By (16) the term \(-nA\) is a sum of multiples of the angular roots with infinitesimal multipliers since each root is infinitesimal. In the remaining term use \(\delta Y=\delta Y_1\). The part involving \(Dq_1\) is
\[
 -cd\,B_*(bQ+DQ)_a(Z^m V_b-V_a)
\]
and has zero diagonal. Use the test with \(G_0=B_*\), exponents \(0,m\), and \(D_0=I/2\), by (19). The contribution of \(D\psi\) is absent if \(\psi=0\). Otherwise write \(\psi\sim s u^\beta\) as above and use
\[
 G_0=u^{\beta+a-n}w_a^m,\qquad
 \frac{G_0}{\sqrt{B_*}}=u^{\beta+(a-b-n)/2}w_a^{(m-k)/2}.
 \tag{21}
\]

The ratio in (21) has strictly positive value by (10), (12) and 7C. The term to which we apply 8C is \(-c G_0 (D\psi/u^\beta)_a (Z^m V_b-V_a)\). Its displayed unit coefficient is bounded and the diagonal is zero.

\textbf{8E. Archimedean shifts.} In the archimedean case the current radial parameter \(u\) has value 1 and the independent \(w\) has irrational value \(\eta>0\). The group in these units is \(\mathbb Q+\mathbb Q\eta\). Every nonzero polynomial in \(u,w\) has a unique least monomial. Positive real rescalings preserve all polynomial signs and extend by ordered real closure, giving the independent sign test of $\S$5. For collinear support retain the parameters chosen in $\S$7. Before exchange \(u=X\). After exchange one uses \(u'\) from 7D, still of value 1, and drops primes. A strict gap \(v(qY)>n\) admits a rational split by real density, and equality gives an interior rational split by collinearity. Thus only (9) could be needed, never the correction of $\S$9.

In (21) write the ratio as \(u^\xi w_a^t\). For \(\sigma=0\) and \(\psi\ne0\), its value \(\xi+t\eta\) is strictly positive. Indeed its square differs from \((D\psi)^2/(EM)\) by a unit, and \(Dq_1/\sqrt{EM}\) is infinitesimal. For \textbf{any} rational shift \(s\) take rational \(j\) satisfying
\[
 -s\eta<j<\xi+(t-s)\eta .
\]
Then \(u^\xi w_a^t Z^s=(u^{\xi-j}w^{t-s})_a(u^jw^s)_b\) has two infinitesimal factors. This is exactly the bound for the first-order test of 8C, with arbitrarily large finite shift intervals. For positive \(\sigma\), \(\xi+t\eta=0\) forces \(\xi=t=0\), giving 8G below or the switch of 7D. No archimedean discreteness is used.

\textbf{8F. Shift table.} Suppose \(\sigma=0,\ \psi\ne0\). Write \(\eta=v(w)>0\) in units of \(v(u)=1\) with the cut convention of 7A. In (21) put
\[
 \xi=\beta+(a-b-n)/2,\qquad t=(m-k)/2,\qquad
 G_0/\sqrt{B_*}=u^\xi w_a^t .
\]
The table gives the step supplying the shifts for 8C. A dash excludes a sign pair because \(\xi+t\eta\le0\), contrary to 8D. A conditional entry is excluded unless its strict inequality holds.

\begin{center}\small
\begin{tabular}{p{0.165\linewidth}|p{0.165\linewidth}|p{0.165\linewidth}|p{0.165\linewidth}|p{0.165\linewidth}}
Cut of \(\eta\) & Sign of \(\xi\) & \(t<0\) & \(t=0\) & \(t>0\) \\ \hline
Archimedean & \(-\) & --- & --- & 8E if \(t\eta>-\xi\) \\
Archimedean & \(0\) & --- & --- & 8E \\
Archimedean & \(+\) & 8E if \(\xi>-t\eta\) & 8E & 8E \\
Infinitesimal & \(-\) & --- & --- & --- \\
Infinitesimal & \(0\) & --- & --- & 8F.3 \\
Infinitesimal & \(+\) & 8F.1 & 8F.1 & 8F.1 \\
Infinite & \(-\) & --- & --- & 8F.3 \\
Infinite & \(0\) & --- & --- & 8F.3 \\
Infinite & \(+\) & --- & 8F.2 & 8F.3 \\
\end{tabular}\end{center}

\textbf{8F.1. Arbitrary rational shifts.} For infinitesimal \(\eta\) and \(\xi>0\), choose rational \(0<j<\xi\) in the factorization of 8E. Both separate values \(\xi-j+(t-s)\eta\) and \(j+s\eta\) are positive for every rational \(s\). Here and in 8E one can take \(D_0\) to be the interval with endpoints \(0,m\).

\textbf{8F.2. Zero shift.} For infinite \(\eta\) and \(t=0\), positivity forces \(\xi>0\). Take \(D_0=\{0\}\). The multiplier \(u^\xi\) is infinitesimal and \(m=k\) gives \(h/2=m\), so \(I/2\) contains both required exponents \(0,m\).

\textbf{8F.3. Shifts between 0 and \(t\).} In these rows \(t>0\). Take \(D_0=[0,t]\). At its endpoints the multipliers are \((u^\xi w^t)_a\) and \((u^\xi w^t)_b\), each infinitesimal by \(\xi+t\eta>0\). For rational \(0\le s\le t\),
\[
 u^\xi w_a^t Z^s
 =\big((u^\xi w^t)^{1-s/t}\big)_a
  \big((u^\xi w^t)^{s/t}\big)_b\in\mathfrak m_C .
\]
The interval \(I/2+D_0\) contains \(0\) and \(m=h/2+t\), regardless of the sign of \(h\).

Thus 8C applies to the \(D\psi\) term in every admissible row. If \(\psi=0\), the \(Dq_1\) test in 8D alone suffices. This proves (6) when \(\sigma=0\). Apply 4A, undo the normalization and add back (9) if used.

\textbf{8G. Positive mixed proportion.} Suppose \(0<\sigma<\kappa\). The constants \(c,d\) are real and nonzero, \(m,k\ne0\). With \(T=w\partial_w\), \(M=Tq/TY\sim (dk/cm)u^{b-a}w^{k-m}\). In particular \((D(q-\psi))^2/(EM)\) is infinitesimal by (13). Thus positive \(\sigma\) requires \(\psi\sim s u^\beta\), with \(\beta=v(q)\ne0\) by the distinct valuations and the choice of the radial part. Since \(D\psi\sim\beta s u^\beta\), independence of values implies
\[
 k=m,\quad 2\beta=n+b-a,\quad d/c>0,\qquad
 \sigma=(\beta s)^2c/d .
\]
In particular the product \(Yq\) admits a rational split at \(n-\beta\) if unrestricted in position. Any correction (9) has both relative jets zero.

Define
\[
 \omega=u^{(a+b-n)/2}w_a^m,\quad B_*=\omega^2,\quad
 g=\omega(Z^m-1),\quad R_q=Dq/u^\beta .
\]
Both \(\omega\) and \(\omega Z^m\) lie in \(\mathfrak m_C\), being the copies of the same infinitesimal monomial. Also
\[
 R_q=\frac{D\psi}{u^\beta}
        +d\,u^{b-\beta}w^m(bQ+DQ),\qquad
 \operatorname{st} R_q=\beta s,
\]
since \(b-\beta=(a+b-n)/2\). From (16) and \(a+\beta-n=(a+b-n)/2\), the exact computation in \(C\) is
\[
\begin{aligned}
 J&=-nA-\frac{(Dq)_a}{E}\delta Y\\
  &=-nA-c R_{q,a}\omega(Z^m V_b-V_a)\\
  &=-nA-c R_{q,a} V_b\,g-c R_{q,a}\omega\delta V,\\
 J-(-\beta sc)g
  &=-nA-c(R_{q,a} V_b-\beta s)g-cR_{q,a}\omega\delta V .
\end{aligned} \tag{J1}
\]

We prove membership of all three terms in the last line in \(\mathfrak m_C\mathcal I\), for a \textbf{finitely generated} ideal of reservable roots. The available generators from (20), with \(I\) the closed interval of endpoints \(0,2m\) in either order, are
\[
 \omega(Z^i-Z^j),\qquad \omega Z^i\delta l,\qquad i,j\in I/2,\quad l\in B .
\]
We need an ideal generated by a finite sublist. Include \(g\).

\begin{itemize}
\item Write \(A=\omega^2(C_0'+C_1'Z^m+C_2'Z^{2m})\) with \(C_i'\in C\) by (18) and its actual unit coefficients. The ordinary diagonal of \(B'=C_0'+C_1'+C_2'\) is zero. Write \(B'=\sum e_i\delta l_i\) with \(e_i\in C\). This follows by subtracting the first-side evaluation in each separate summand of \(B'\). Then
\end{itemize}
\[
 A=\sum_i(\omega e_i)(\omega\delta l_i)
    +[\omega C_1'+(\omega+\omega Z^m)C_2']g .
\]
Include the displayed difference roots. Every multiplier has zero residue.
\begin{itemize}
\item The second term on the last line of (J1) has a multiplier of zero residue since \(\operatorname{st}V_b=1\).
\item We need an explicit expression for \(\omega\delta V\) since \(R_{q,a}\) may be a unit. Choose \(i_0\) strictly between \(0\) and \(m\), rational. The cost of replacing \(\omega\delta V\) by \(\omega Z^{i_0}\delta V\) is \(\delta V\) times the available root \(\omega(1-Z^{i_0})\). For an infinitesimal monomial \(l=u^\eta w^\nu\) choose \(N\) with \(i_0+\nu/N\in I/2\). The exact formula
\end{itemize}
\[
 \omega Z^{i_0}\delta l=
 \sum_{j=0}^{N-1}
 (l^{1-j/N})_a(l^{j/N})_b\,
 \omega\big(Z^{i_0+\nu/N}-Z^{i_0}\big)
\]
has zero-residue coefficients. For \(V\) use Lemma 1 to present it in finitely many such arguments \(U\) and auxiliary variables \(W\). In (G8) one has
\(\delta W=A_1\delta U+\sum B_{ij}t_it_j\), \(t=(\delta U,\delta W)\), with bounded coefficients. Multiply by \(\omega Z^{i_0}\). The linear terms use the finite formula just given. Each remaining term has a generator \(\omega Z^{i_0}t_j\) multiplied by \(B_{ij}t_i\in\mathfrak m_C\). This needs no recursion on the auxiliary variables.

Taking the union of those finite lists gives the promised ideal. Consequently
\[
 J\equiv t_*g\pmod{\mathfrak m_C\mathcal I},\qquad
 t_*=-\beta sc,\quad c_*=cd/2,\quad
 t_*^2/(4c_*)=\sigma/2 .                                  \tag{J2}
\]

\textbf{8H. Paying for the mixed square.} The principal polynomial in (18) is now \(c_*(Z^m-1)^2\). Before multiplication by \(B_*\), the error is negligible by Lemma 2. Subtracting \(c'(Z^m-1)^2\) for \(0<c'<c_*\) leaves a positive fraction of the principal margin. Apply 8B to reserve a small positive multiple of the sum of squares of the entire finite list, including \(g\), after weighting by \(B_*\). Equations (J1)--(J2) give precisely the other hypothesis of (17). The derivative condition is (L). Step 7F and then $\S$4 give the certificate, again restoring any correction (9).

\section*{9. The correction when no rational split exists}

\textbf{9A. Input.} Assume \([n-v(q),v(Y)]\) contains no rational. By 6D--6E both leading angular exponents are nonzero, their signs are opposite and \(h=m+k>0\). Thus \(m<0\) or \(m>h\).

Take \(\phi=\psi=0\) and write \(Y=c u^a w^m V,\ q=d u^b w^k Q\), with both units of residue 1. The leading coefficient of \(M\) is \(dk/(cm)>0\), so \(cd<0\). In particular \(W=-q_aY_b\) is a product of separate positive factors, moving a sign between sides if needed. Also \(\sigma=0\) since \((Dq)^2/(EM)\) is a bounded multiple of \(u^{a+b-n}w^h\).

\textbf{9B. Large-value choices.} First let \(v(w)\) exceed every rational multiple of \(v(u)\). In the absolute tensor use \(r=u_b/u_a,\ Z=w_b/w_a\), retaining \(Z\) as notation for its image under \(\pi\). Choose the nearer endpoint \(j\) to the exterior exponent \(m\). Put \(l=h/2\) and choose the following parameters.

\begin{center}\small
\begin{tabular}{p{0.21\linewidth}|p{0.21\linewidth}|p{0.21\linewidth}|p{0.21\linewidth}}
Orientation & \(j\) & \(\gamma\) & Side having no \(w\)-power at the first new term \\ \hline
\(m<0\) & \(0\) & \(n/2-a\) & second \\
\(m>h\) & \(h\) & \(b-n/2\) & first \\
\end{tabular}\end{center}

Put \(\alpha=j-m,\ \tau=(l-m)/\alpha>1,\ N=r^\gamma Z^\alpha\). For \(s=1,\tau\) set
\[
 i_s=m+s\alpha,\qquad i_1=j,\quad i_\tau=l,\qquad
 \lambda_1=\frac{\tau}{\tau-1},\quad
 \lambda_\tau=-\frac1{\tau-1}.
\]
Then \(\sum\lambda_s=1,\ \sum s\lambda_s=0\). Subtract
\[
 W(1-\textstyle\sum_s\lambda_s N^s)
 =\frac{\tau W}{\tau-1}\big[(1-1/\tau)+(1/\tau)N^\tau-N\big] . \tag{22}
\]
This is SOS in the absolute field tensor by the rational weighted AM--GM identity of 3B. Its inputs are separate positive monomials and \(W\) is itself a separate square. This preliminary identity takes place before any bounded-coefficient claim. In particular \(W\) by itself need not belong to \(C_0\).

For the corrected slack \(S^\sharp=S-W+\sum_s\lambda_s WN^s\), the exact split for \textbf{both} new terms is
\[
 \frac{WN^s}{u_a^n}
 =(-cd)\,r^{n/2}
 \left(u^{b-s\gamma-n/2}w^{h-i_s}Q\right)_a
 \left(u^{a+s\gamma-n/2}w^{i_s}V\right)_b .                 \tag{N1}
\]
The pairs of monomials in these two coefficients are as follows.
\[
\begin{array}{c|c|c}
 &\text{first}&\text{second}\\ \hline
 s=1,\ j=0 & u^{a+b-n}w^h & 1\\
 s=1,\ j=h & 1 & u^{a+b-n}w^h\\
 s=\tau,\ \text{either} &
 u^{b-\tau\gamma-n/2}w^{h/2} &
 u^{a+\tau\gamma-n/2}w^{h/2}
\end{array}
\]
Every monomial with a positive \(w\)-power is infinitesimal for every rational \(u\)-exponent, including negative ones. Thus each product has zero residue. The three untouched terms are
\[
 (H/u^n)_a+r^n(F/u^n)_b-r(p/u^{n-1})_a .
\]
Their coefficients have value zero in the valuation, hence are bounded units. This exhausts the radial expression. All first-side coefficient derivatives are bounded by 4D. Its principal polynomial remains \(P\).

\textbf{9C. Corrected angular coefficients.} By \(TF=qTY\) and Lemma 1(C), take \(F=F_0+F_1\), \(F_0\in L\), and put
\[
 U=\frac{F_1}{u^{a+b}w^h},\qquad
 U'=\frac{qY-F_1}{u^{a+b}w^h},\qquad
 \operatorname{st}U=cd\,m/h,\quad
 \operatorname{st}U'=cd\,k/h .
\]
Indeed the logarithmic derivative multiplies the first transverse coefficient by \(h\), and the product on the right has coefficient \(cdm\). Both units are bounded. Write \(B_*=u^{a+b-n}w_a^h\) after applying \(\pi\). For \(f^\sharp=S^\sharp/u_a^n\) put \(A^\sharp=\pi f^\sharp,\ J^\sharp=\pi(\partial f^\sharp)\). We get
\[
 A^\sharp/B_*=U_b Z^h+U'_a-cd\, Q_a V_b\sum_s\lambda_s Z^{i_s}.
 \tag{N2}
\]
This follows directly from \(H-Xp=qY-F\). The actual value and angular first derivative on the ordinary diagonal vanish by tangency and the double vanishing of the bracket at \(N=1\). For the principal polynomial, the same equations follow from \(\sum\lambda_s=1,\ \sum\lambda_s i_s=m\). The middle coefficient is \(cd/(\tau-1)<0\). The equations on the other two coefficients therefore give exactly
\[
 \frac{-cd}{2(\tau-1)}(Z^{h/2}-1)^2 .
\]
This supplies the interval margin. For each rational \(t\in[0,h]\) use
\[
 B_* Z^t=
 (u^{(a+b-n)(1-t/h)}w^{h-t})_a
 (u^{(a+b-n)t/h}w^t)_b .                                    \tag{N3}
\]
The endpoints have a unit factor 1. All other factors are infinitesimal. Halving gives the required bounds for every weighted angular root, including roots introduced for errors by Lemma 2.

\textbf{9D. Radial derivative.} Let \(\Theta=Dq/q=b+DQ/Q\in B\). Differentiate \(H_a+F_b-p_a X_b+\sum_s\lambda_s WN^s\) on the first side, using \(DH=X Dp+Y Dq,\ \partial(WN^s)=(\Theta_a-s\gamma)WN^s\). Hence
\[
 J^\sharp+nA^\sharp=
 B_* cd\,Q_a\left[\Theta_a V_a-
 V_b\sum_s\lambda_s(\Theta_a-s\gamma)Z^{i_s}\right].           \tag{N4}
\]
There is no remaining exponent \(m\) outside the interval. The coefficient sum inside the bracket has ordinary diagonal zero by the two identities for \(\lambda_s\). All coefficients in (N2) and (N4) lie in \(C\).

Here one can bypass the general subdivision test in 8C. Write \(\rho_0=\sqrt{B_*}\), \(\rho_1=\sqrt{B_*}Z^{h/2}\) in \(\mathfrak m_C\). For either expression \(B_*\sum_{t=0,h/2,h}C_t Z^t\) of zero ordinary diagonal, write \(\sum C_t=\sum e_i\delta l_i\), \(e_i\in C,\ l_i\in B\). The expression equals
\[
 \sum_i(\rho_0 e_i)(\rho_0\delta l_i)+
 [\rho_0 C_{h/2}+(\rho_0+\rho_1)C_h](\rho_1-\rho_0).
\]
Each multiplier has residue zero, and every root on the right is reservable by (20) for \(I=[0,h]\). This proves (6) for \(J^\sharp\). Apply 4D--4E and 4A, undo the positive normalization, and add back (22). All these operations preserve SOS in the absolute field tensor.

\textbf{9E. Small-value choices.} If \(0<v(w)<1/M_1\) for every positive integer \(M_1\) in the no-split case, then \(a+b=n\) and \(h>0\) directly from the cut and the strict inequality. Take \(\gamma=n/2-a\) and a positive rational \(\varepsilon\) with
\[
 \varepsilon<\min\{h/|j-m|,\ n/(2(1+|\gamma|))\},\quad
 l=j+\varepsilon(j-m),\quad \tau=1+\varepsilon .
\]
Then \(0<l<h\), both \(e_s=a+s\gamma\) lie in \((0,n)\), and the split in (N1) becomes
\[
 WN^s/u_a^n=(-cd)r^{e_s}(w^{h-i_s}Q)_a(w^{i_s}V)_b .
\]
Equations (N2)--(N4) hold with that \(l\). The angular principal coefficients at \(0,h\) are the positive mass \(-cd/(\tau-1)\) times \(1-l/h,l/h\) respectively, by the two vanishing jets. The interval margin follows by weighted AM--GM or the exact double root test. For any \(t\in[0,h]\) rational, use
\[
 B_*(Z^t-1)=(\sqrt{B_*}Z^{t/2}+\sqrt{B_*})
                 (\sqrt{B_*}Z^{t/2}-\sqrt{B_*})
\]
in the same ideal argument. This also explains why no special property of the midpoint is needed for the first jet. Here \(j=0\) for \(m<0\) and \(j=h\) for \(m>h\) as before. Apply (6) and 4A, undo the normalization and restore (22).

\section*{10. The strip certificate in rational rank one}

\textbf{10A. The shared radial argument.} All values are rational multiples of \(v(u)\), so an unrestricted split always exists. Apply 6C if necessary. For the jet calculation prepare the contact functions including \(Y,q,F,M\) in the strip already chosen by 2H and (7), with \(M=u^\mu U,\ U(0,0)=M_0>0\), common variables \(t=u^{1/N},z\). The relation \(q_z=u^\lambda M\) and the unit form of \(q\) give \(\mu+\lambda\ge v(q)\). Consequently
\[
 D_*=u^{\mu+2\lambda-n}\in\mathfrak m_B,\qquad
 \mu+2\lambda>v(q)+v(Y)\ge n.
\]
This uses the angular pair after a switch if one was needed. Then \(F_{zz}=u^{2\lambda+\mu}U\) since \(X\) is radial. Subtract the constant and linear Taylor terms of \(F\) in \(z\) at zero and divide by \(u^{2\lambda+\mu}\) to obtain \(G\). The analytic extension follows by integrating the convergent series for \(U\) twice in \(z\). The formula on \(u>0\) is algebraic, so the extension satisfies the same polynomial by analyticity and is Nash by Lemma 1, Step 4. Applying (16) after identifying the two radial copies gives
\[
 A=D_*[G_b-G_a-(G_z)_a\delta z],\quad
 J=-nA-\frac{(Dq)_a}{\sqrt{Eu^\mu}}\,g,\qquad
 g=\sqrt{D_*}\delta z .
\]

\textbf{10B. Exact Taylor subtraction.} We must choose particular lifts since (L) need not hold. Put \(\delta z=z_b-z_a\). Use a finite implicit system \(\Phi(t,z,W)=0\) containing \(G\) among its outputs. Put \(v_0=(\delta z,\delta W)\) and let \(\mathcal J\) be the ideal of its entries in \(C\). Taylor expansion of the polynomial equations on the first side, with \(t\) shared, gives
\[
 \delta W=(W_z)_a\delta z
 -\tfrac12(\Phi_W^{-1})_a(\Phi_{(z,W)(z,W)})_a[v_0,v_0]
 \pmod{\mathcal J^3}.
\]
In the quadratic term replace \(v_0\) by \((1,(W_z)_a)\delta z\) modulo \(\mathcal J^2\). Twice differentiating the implicit equations identifies the result as \((W_{zz})_a(\delta z)^2/2\) for the quadratic term including its sign and inverse. Since \(\mathcal J\subset\mathfrak m_C\), the bracket in \(A\) equals \((M_0/2)(\delta z)^2\) modulo \(\mathfrak m_C\mathcal J^2\). Moreover \(v_0=b_0\delta z\bmod\mathfrak m_C\mathcal J\) for \(b_0=(1,W_z(0,0))\).

\textbf{10C. A positive reserve.} For any \(0<c'<M_0/2\) choose \(\epsilon>0\) with \(d=M_0/2-c'-\epsilon\|b_0\|^2>0\). Subtracting \(c'(\delta z)^2\) from the bracket leaves exactly
\[
 d(\delta z)^2+v_0^t(\epsilon\,\mathrm{Id}+E_0)v_0 ,
 \qquad E_0=E_0^t,\quad (E_0)_{ij}\in\mathfrak m_C.
\]
Indeed the omitted cubic terms and every difference from a real residue in the preceding equalities give explicit zero-residue multipliers of quadratic products. All coefficients are sums of products of separate Nash germs at \((0,0)\), since the only inverse used is the first-side Jacobian inverse. The matrix square construction in 3C and 4F takes separate roots of germs with strictly positive residue, still Nash there. Choose those representatives in \(C_0\), using the first-side copy for any shared radial argument. The derivative at fixed \(z\) acts by \((t/N)\partial_t\) on such germs. Every root multiplied by \((\sqrt{D_*})_a\) and its first-side derivative therefore have zero residue. The displayed matrix can also reserve \(\epsilon/2\) times the identity. The mixed multiplier is bounded by (10) and its squared residue equals \(\sigma M_0\).

\textbf{10D. Jet test.} Put \(c_*=M_0/2\) and let \(t_*\) be the residue of \(-(Dq)_a/\sqrt{Eu^\mu}\). If it vanishes then \(J\in\mathfrak m_C(g_i)\) for the reserved angular roots and the remaining roots of \(A\), since \(-nA\) already has this form. Otherwise \(t_*^2/(4c_*)=\sigma/2\) and \(J-t_*g\) has the same membership, using also the scaled differences in the reserve. Indeed \(A=D_*v_0^t C_1 v_0\) for a bounded coefficient matrix \(C_1\), so \(-nA\) has infinitesimal multipliers already on the scaled difference list. Equations (6) and (17) therefore give the two cases by 4A and 7F. Undo the positive normalization and restore any correction (9).

\section*{11. The compact conclusion}

\textbf{11A. Exhaustion.} Section 1 reduces every extreme pair either to D1 on a curve-generated compact hull or to (1). For (1) the leading support in $\S$5 is a triangle with its interior term, or collinear. The former case is settled by 5D. For the latter, $\S$$\S$6--7 give the radial margin and either the original or the exchanged chart. An unrestricted rational split in rational rank two gives $\S$8. Its absence gives $\S$9. Rational rank one gives $\S$10. In each branch $\S$4 lifts from the relative tensor when necessary. The certificates are finite in \(\mathbb F\otimes_{\mathbb R}\mathbb F\). Undoing positive separate factors and any tensor flip preserves SOS.

\textbf{11B. Application of the criterion.} The embeddings in 1G and the extreme-pair calculation in 1B give D1 for every real closed extension, every permitted affine function and every point of the extended compact body. Sufficiency in D1 gives the compact-body assertion. Smaller affine dimensions are covered by D3.

\section*{12. From compact bodies to arbitrary convex semialgebraic sets}

\textbf{12A. Conditional reduction.} Assume every real semialgebraic body in \(\mathbb R^3\) is a shadow. We prove the same conclusion for any convex semialgebraic \(S\subseteq\mathbb R^3\). The empty set has an infeasible scalar pencil. Identify any affine hull of dimension at most two with a subspace of the plane and use D3. Discard empty pieces throughout.

\textbf{12B. Exact cones --- PROVED.} For a shadow with pencil \(A+M(x)+N(y)\succeq0\), its cone of positive multiples of \((1,x)\) plus the origin is a shadow. With a free scalar \(s\) use the homogeneous pencil
\[
 tA+M(x)+N(y)\succeq0,\quad t\ge0,\qquad
 \begin{pmatrix}t&x_i\\x_i&s\end{pmatrix}\succeq0
 \quad\text{for every }i.
\]
For \(t>0\) divide by \(t\) and take \(s\) sufficiently large for the extra blocks. At \(t=0\) this forces \(x=0\), and the origin is feasible with zero auxiliaries. Positive \(t\) alone can be imposed by \(\left(\begin{smallmatrix}t&1\\1&s\end{smallmatrix}\right)\succeq0\). Thus the exact convex hull of a finite union of shadows is a shadow by summing their cones and slicing at total weight 1, and specified weights can be required strictly positive. In particular the cone representation from D3 can be chosen homogeneous in all variables. The zero slice contributes only the origin.

\textbf{12C. Orthants.} Split the given set into its intersections with the eight closed orthants. On each, with sign vector \(e\), apply
\[
 x\longmapsto z=\frac{x}{1+e\cdot x}.
\]
The image is bounded, convex and semialgebraic. Convexity follows by reweighting segment coefficients by their positive denominators. Invert by taking the preceding cone of the bounded image, slicing at \(t-e\cdot z=1\) and projecting to \(z\). This works also for nonclosed sets and arbitrary lineality. The exact finite hull of the pieces is the original set. Indeed \(e\cdot z<1\) and \(\sum |z_i|=e\cdot z\) in the image. The slice excludes the origin and gives \(t(1-e\cdot z)=1\) for the normalized image point \(z\), recovering \(x=z/(1-e\cdot z)\).

\textbf{12D. Bounded case.} It remains to treat a bounded full-dimensional convex semialgebraic \(S\). Put \(K=\overline S\), a compact body and hence a shadow by hypothesis. Then \(\operatorname{int}K\subset S\), since every interior point is surrounded by a simplex with vertices approximable by points of \(S\). The interior is a shadow by D4.

\textbf{12E. Bounded curves.} We will use the following \textbf{exact} curve hull fact. For a bounded semialgebraic set \(T\) of dimension at most one, \(\operatorname{conv}T\) itself is a shadow even if \(T\) is nonclosed. Decompose \(T\) into finitely many points and arcs, each parametrized semialgebraically and continuously on \((0,1)\). Lift an arc \(\gamma(s)\) by the extra coordinate \(1/[s(1-s)]\). The closed convex hull of the lift is a shadow by D2 applied to the semialgebraic lifted curve of dimension one, with no boundedness requirement. Its projection equals the exact hull of the arc. Indeed in any converging sequence of convex combinations use a fixed finite number of terms by Carath\'eodory and pass to subsequences of weights and parameters. A positive limiting weight prevents escape of its parameter to either endpoint because heights are positive and total height bounded. Terms of limiting weight zero disappear in the projection by boundedness. Take a finite hull to finish.

\textbf{12F. Retained extreme points.} Let \(U\) be the relative interior in \(\partial K\) of the retained extreme points \(S\cap\operatorname{ext}K\), intersected with the open smooth positive-curvature locus. All other retained extreme points form a semialgebraic set of dimension at most one by the constant-rank argument of $\S$1. Include their exact hull. To obtain \(\operatorname{int}K\cup U\), use the compact family of unit supporting inequalities at points of \(\partial K\setminus U\). Intersect the corresponding \textbf{weak} half-spaces with a large box containing \(K\) in its interior, giving a compact convex body \(B'\) semialgebraic by quantifier elimination. Then
\[
 K\cap\operatorname{int} B'=\operatorname{int}K\cup U.
\]
Every support at an excluded point prevents that point being interior. Conversely a point of \(U\) cannot share a supporting plane with a different point, and compactness gives uniform slack. The empty support family is harmless. Apply the compact hypothesis to \(K,B'\) and D4 to \(B'\).

\textbf{12G. Facets.} There are finitely many facets. Their relative interiors are disjoint open subsets of the boundary and the family is semialgebraic, hence has dimension zero by the fiber dimension theorem. Include \(S\) intersected with each entire facet by the planar theorem. More explicitly, index facets by their unit outward normals. The incidence set over these normals has two-dimensional fibers and projects injectively when restricted to their relative interiors into \(\partial K\). Each intersection is a convex semialgebraic subset of its supporting plane, with D3 applying also when only part of the facet is retained.

\textbf{12H. Exposed segments.} A remaining nonextreme point belongs to the relative interior of a one-dimensional exposed face. Indeed a supporting plane contains a segment having the point in its relative interior, and a two-dimensional contact has already been covered. Use only exposed segments \(D\) not contained in any facet. Their different relative interiors are disjoint. The family indexed by lexicographically ordered endpoint pairs has dimension at most one by the fiber dimension theorem applied to the incidence of relative interiors. For a segment meeting \(S\), the endpoints of the closure of \(D\cap S\) depend semialgebraically on the index, and all retained endpoints, including singleton intersections, are handled by the exact curve hull fact.

\textbf{12I. Paired endpoints.} For the nondegenerate intersections let \(l(D),r(D)\) be both endpoints, whether retained or omitted, and \(m(D)\) their midpoint. Take the exact convex hull of the bounded curve of \textbf{pairs}
\[
 (e(D),m(D)),\qquad e=l\text{ or }r,
\]
and its homogeneous cone, with coordinates \((t,x,z)\). Also let \(C_m\) be the homogeneous cone of the exact midpoint hull. Choose \((s,y)\in C_m\) with \(s>0\), and require \(s+t=1\). The output is \(x+y\). Write \(T_e\) for the set of pairs above and \(T_m\) for the set of midpoints, so the two cone conditions are explicitly
\[
 (t,x,z)\in(\operatorname{conv}T_e)^c,\qquad
 (s,y)\in C_m=(\operatorname{conv}T_m)^c,\qquad s+t=1,\quad s>0 .
\]
We impose an additional constraint to prevent a missing endpoint of a different segment from extending a truncated interval on \(D\). Both the paired and midpoint sets are bounded semialgebraic images of families of dimension at most one, so 12E applies, including to the pairs in \(\mathbb R^6\). If the family is empty omit this construction.

\textbf{12J. Kernel condition.} Use one homogeneous spectrahedral lift for \(C_m\). Require lifts of \((s,y)\) and \((t,z)\) whose pencil matrices \(A,B\) satisfy
\[
 \begin{pmatrix}A&B\\B&\lambda I\end{pmatrix}\succeq0
 \quad\text{for some }\lambda .
\]
This is equivalent to \(\ker A\subseteq\ker B\) by the Schur complement on the range of \(A\). Hence \(A-\epsilon B\succeq0\) for some \(\epsilon>0\), so \((s,y)-\epsilon(t,z)\in C_m\). Conversely for proportional projected vectors with the second a nonnegative multiple of the first, proportionally scaled lifts work. Indeed positivity of the block forces \(B\) to annihilate \(\ker A\) by testing on its zero quadratic vectors. On the range of \(A\), the restriction is positive definite, so under this kernel inclusion a large \(\lambda\) works and a sufficiently small positive multiple of \(B\) can be subtracted. Homogeneity of the same pencil then permits subtraction of the lifted vectors. This is the symmetric case of D4. The construction contains every interior point of each retained interval by mixing a midpoint with its own endpoint. At the midpoint itself use \(t=0\). All constraints, including \(s>0\) by 12B, describe a shadow after projection.

\textbf{12K. Containment.} Every output lies in \(K\) by convexity, since the two endpoint and midpoint contributions have masses \(t,s\) summing to one. Suppose the output lies on \(\partial K\). Homogenize a support there as a nonnegative linear functional on the cone of \(K\). Write it as \(H(\tau,v)=\alpha\tau-c\cdot v\). Then
\[
 0=H(1,x+y)=H(s,y)+H(t,x),\qquad
 0\le H(s,y)-\epsilon H(t,z).
\]
All three individual values are nonnegative because the points lie in \(K^c\). Thus all three vanish. The contact plane contains some midpoint from the positive midpoint combination. Its contact face must therefore be the corresponding \(D\), since \(m(D)\) lies in the relative interior of \(D\), forcing the contact to contain \(D\), and \(D\) is in no facet. A one-dimensional face containing this segment equals it because both are full intersections with the line. Every positively weighted pair used for \((t,x,z)\) now has midpoint on that same face, so it comes from that very segment. The output is in the retained interval because the midpoint has positive weight. Interior outputs already belong to \(S\).

\textbf{12L. Assembly.} All pieces lie inside \(S\) and together cover it. Take their exact finite convex hull. This proves the reduction for every bounded set, and the orthant construction proves it without boundedness. Empty sets and points are immediate.

\textbf{Conclusion.} Applying the implication in 12A to 11B gives the asserted result for every convex semialgebraic subset of \(\mathbb R^3\).

\section*{13. Cones in four dimensions}\label{sec:cones}

We prove Corollary~\ref{cor:cones}. A cone here is a convex set $C\subseteq\mathbb R^4$ with $\lambda C\subseteq C$ for every $\lambda>0$; whether $0\in C$ is specified separately, and $C$ need not be closed or pointed. Such a set is closed under addition.

\textbf{Step 1 (exact homogenization).} Let $K\subseteq\mathbb R^d$ be a nonempty convex spectrahedral shadow and $K^c=\{(t,tx):t\ge0,\ x\in K\}$. Then $K^c$ is a spectrahedral shadow~\cite[Lemma~6.6]{sch-curves}. Explicitly, if $K=\{x:\exists y,\ A+M(x)+N(y)\succeq0\}$ with $M,N$ linear, then $(t,z)\in K^c$ if and only if there are $y$ and $s$ with
\[
 t\ge0,\qquad tA+M(z)+N(y)\succeq0,\qquad \begin{pmatrix}t&z_j\\ z_j&s\end{pmatrix}\succeq0\quad(1\le j\le d).
\]
For $t>0$ divide by $t$ and take $s$ large. At $t=0$ the $2\times2$ blocks force $z=0$, so the slice at height zero is exactly $\{0\}$ and not the recession cone of $K$. A strict inequality $b>0$ on a scalar is the condition $\exists s:\ \bigl(\begin{smallmatrix}b&1\\1&s\end{smallmatrix}\bigr)\succeq0$. Finite systems of such conditions combine by block diagonal sums, and linear equations are pairs of inequalities.

\textbf{Step 2 (eight sections).} Let $C$ contain a nonzero point; the cones $\emptyset$ and $\{0\}$ are given by an infeasible constraint and by linear equations. For $i=1,\dots,4$ and $\varepsilon=\pm1$ let $K_{i,\varepsilon}=C\cap\{x:\varepsilon x_i=1\}$. Each is a convex semialgebraic subset of an affine $3$-space, possibly unbounded and not closed, so it is a spectrahedral shadow by Theorem~\ref{thm:main}. Index the nonempty sections by $j$ and consider the set of $x$ for which there are $(t_j,z_j)$ with
\[
 (t_j,z_j)\in K_j^c\ \text{for every }j,\qquad x=\sum_j z_j,\qquad
 \sum_j t_j\ \begin{cases}\ge0 & \text{if }0\in C,\\ >0 & \text{if }0\notin C.\end{cases}
 \tag{C}
\]
By Step 1 this set is a spectrahedral shadow. It equals $C$. If $x\in C$ is nonzero, some $x_i\ne0$; with $\varepsilon$ the sign of $x_i$, the point $x/|x_i|$ lies in $K_{i,\varepsilon}$, so height $|x_i|$ in that block and zero elsewhere represent $x$. If $0\in C$, all blocks zero represent $0$. Conversely a block of height zero contributes $0$, and a block of positive height contributes an element of $C$; a nonempty sum of elements of $C$ lies in $C$. If $0\notin C$, the strict condition forces a block of positive height, and the sum is an element of $C$, hence nonzero.

\textbf{Step 3 (hyperbolicity cones).} Let $p$ be a real form of degree $d\ge1$ in four variables, hyperbolic with respect to $e$, with $p(e)>0$. Write $p(x+se)/p(e)=\prod_{j=1}^d\bigl(s+\lambda_j(x)\bigr)=s^d+c_1(x)s^{d-1}+\dots+c_d(x)$, where the $\lambda_j(x)$ are real. By G\aa rding's theorem the open hyperbolicity cone $\Gamma=\{x:\lambda_j(x)>0\ \forall j\}$ is convex and its closure is $\Lambda=\{x:\lambda_j(x)\ge0\ \forall j\}$; see~\cite[$\S$2]{harveylawson}. Nonnegative roots give nonnegative coefficients, and nonnegative coefficients exclude a positive root in $s$, hence a negative $\lambda_j$. So $\Lambda=\bigcap_j\{c_j\ge0\}$ and $\Gamma=\bigcap_j\{c_j>0\}$ are convex semialgebraic cones, with $0\in\Lambda$ and $0\notin\Gamma$, and Step~2 applies to both. \qed

\textbf{Remarks.} (1) Conversely, the corollary for arbitrary cones implies Theorem~\ref{thm:main}: for a nonempty convex semialgebraic $S\subseteq\mathbb R^3$, the cone $\{0\}\cup\{(t,z):t>0,\ z/t\in S\}$ has slice $S$ at height one. This does not make the hyperbolicity statement equivalent to Theorem~\ref{thm:main}.
(2) The closed hyperbolicity cone needs less than Theorem~\ref{thm:main} in full: it splits off its lineality space, and its pointed part has a compact base, so the compact case (Sections~1--11) and Scheiderer's result for cones in $\mathbb R^3$~\cite[Corollary~6.9]{sch-curves} suffice. The open cone is then its interior~\cite{netzer}.
(3) Example: $p=(t^2-x^2-y^2)(t^2-y^2-z^2)$ is hyperbolic with respect to $(1,0,0,0)$, and $\nabla p=0$ at the boundary point $(1,1,0,1)$, so the boundary is not smooth there. (This cone happens to be a spectrahedron.)

\section*{14. Formal verification}\label{sec:lean}

Lean~4 checks selected finite steps of the proof: case and shift inequalities, the support classification of $\S$5D, interpolation on an interval, two-input AM--GM brackets, ring and jet identities, and the Gram and Schur steps under their stated hypotheses. No numbered result is formalized in full; the margin, lifting and branch arguments, and all of the real algebraic geometry, are proved only in the paper.

The formalization has 75 theorems in seven files of the \texttt{lean/} directory of the release repository, using Mathlib. They contain no \texttt{sorry}, and \texttt{\#print axioms} reports only Lean's three standard axioms for each of them. The statements are finite: roots, powers and jets appear as ring elements and ring maps with stated properties, so Lean does not check that they lie in the rings or supports the proof assigns to them. A fresh AI session, in two rounds, compared the Lean statements with the proof text and found none false; the two lemmas added after its second round were not reviewed. The review record lists the verdicts.

\begin{center}\small
\begin{tabular}{@{}p{0.27\textwidth}p{0.08\textwidth}p{0.57\textwidth}@{}}
\hline
Result & Lean & What Lean checks\\\hline
Theorem~\ref{thm:main} & no & --- \\
Corollary~\ref{cor:cones} & no & --- \\
$\S$1 Reduction & no & --- \\
Lemma~1 ($\S$2) & no & --- \\
Lemma~2 ($\S$3) & partial & AM--GM brackets as weighted squares; coefficient splitting and square completion ($\S$3C); (G6), (G7); interval interpolation ($\S$3D); the Gram identity and Schur step ($\S$3G); a Gram factor from a positive definite residue, assuming the scalar step\\
$\S$4 Lifting & partial & the jet identities of $\S$4B and the decomposition of $\S$4C\\
$\S$5 Leading terms & partial & the support classification of $\S$5D\\
$\S$6 Fourth term & partial & the split cases of $\S\S$6A--6D, the exponents and bracket of (9)\\
$\S$7 Curvature test & partial & (11), (16), $\S$7D.2, $\S$7D.3, and the identities of $\S$7F\\
$\S$8 Rank two & partial & the 27 sign cells and shifts ($\S\S$8E--8F), the subdivision of $\S$8C as used there, the cancellation and sign of (18), (J1) and the constant identity in (J2)\\
$\S$9 Correction & partial & $\tau>1$, (22), (N2), (N4) with linked rates, the root decomposition\\
$\S\S$10--12 & no & --- \\\hline
\end{tabular}
\end{center}

\section*{Role of AI}

AI assisted the derivations, the formalization, the literature search and the exposition under the author's direction. The Lean kernel checks the formal proofs; a process-separated AI review compared the formal statements with the proof. Process-separated AI reviews checked the proofs; they are not independent expert peer review, and no independent human expert has examined the proofs. The release repository records the sources, the reviews and their dispositions.

\section*{Release history}
{\sloppy Version 1.0.0 was released publicly at {\def\UrlBreaks{\do\/\do-}\url{https://github.com/jeff-kline/spectrahedral-shadows-three-dimensions}} on January 3, 2027, at 20:14 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25933685}{doi:10.5281/zenodo.25933685}, was registered in the same minute. It contains every result and proof stated here. This copy differs from it only in the title block and this section.\par}


\begin{thebibliography}{99}\small
\bibitem{conrad} K.~Conrad, \emph{Separability II}, expository notes, \url{https://kconrad.math.uconn.edu/blurbs/galoistheory/separable2.pdf}.
\bibitem{coste} M.~Coste, \emph{An Introduction to Semialgebraic Geometry}, lecture notes, \url{https://perso.univ-rennes1.fr/michel.coste/polyens/SAG.pdf}.
\bibitem{harveylawson} F.~R.~Harvey and H.~B.~Lawson, \emph{Hyperbolic polynomials and the Dirichlet problem}, \href{https://arxiv.org/abs/0912.5220}{arXiv:0912.5220v2}.
\bibitem{heltonnie09} J.~W.~Helton and J.~Nie, \emph{Sufficient and necessary conditions for semidefinite representability of convex hulls and sets}, \href{https://arxiv.org/abs/0709.4017}{arXiv:0709.4017v3}.
\bibitem{heltonnie10} J.~W.~Helton and J.~Nie, \emph{Semidefinite representation of convex sets}, \href{https://arxiv.org/abs/0705.4068}{arXiv:0705.4068v5}.
\bibitem{hv} J.~W.~Helton and V.~Vinnikov, \emph{Linear matrix inequality representation of sets}, \href{https://arxiv.org/abs/math/0306180}{arXiv:math/0306180v1}.
\bibitem{lpr} A.~S.~Lewis, P.~A.~Parrilo and M.~V.~Ramana, \emph{The Lax conjecture is true}, Proc.~Amer.~Math.~Soc.~133 (2005), 2495--2499, \href{https://doi.org/10.1090/S0002-9939-05-07752-X}{doi:10.1090/S0002-9939-05-07752-X}.
\bibitem{lebl} J.~Lebl, \emph{Tasty Bits of Several Complex Variables}, lecture notes, \url{https://math.okstate.edu/people/lebl/scv-s19/scv.pdf}.
\bibitem{netzer} T.~Netzer, \emph{On semidefinite representations of non-closed sets}, \href{https://arxiv.org/abs/0907.2764}{arXiv:0907.2764v3}.
\bibitem{netzersanyal} T.~Netzer and R.~Sanyal, \emph{Smooth hyperbolicity cones are spectrahedral shadows}, \href{https://arxiv.org/abs/1208.0441}{arXiv:1208.0441v1}.
\bibitem{openai-hyp} OpenAI, \emph{Hyperbolicity cones without semidefinite lifts}, preprint, 5 October 2026, \url{https://github.com/openai/math}.
\bibitem{pr} A.~Parusi\'nski and G.~Rond, \emph{The Abhyankar--Jung theorem}, \href{https://arxiv.org/abs/1103.2559}{arXiv:1103.2559v2}.
\bibitem{hexagon-ten} requirebuzz (pseudonym), \emph{A ten-dimensional compact convex semialgebraic set without a semidefinite lift}, \href{https://hexagonmath.org/abs/2701.00707}{Hexagon 2701.00707v1}, 1 January 2027.
\bibitem{rond} G.~Rond, \emph{Artin approximation}, \href{https://arxiv.org/abs/1506.04717}{arXiv:1506.04717v4}.
\bibitem{sch-curves} C.~Scheiderer, \emph{Semidefinite representation for convex hulls of real algebraic curves}, \href{https://arxiv.org/abs/1208.3865}{arXiv:1208.3865v4}.
\bibitem{sch-shadows} C.~Scheiderer, \emph{Spectrahedral shadows}, \href{https://arxiv.org/abs/1612.07048}{arXiv:1612.07048v3}.
\bibitem{sch-tensor} C.~Scheiderer, \emph{Second-order cone representation for convex subsets of the plane}, \href{https://arxiv.org/abs/2004.04196}{arXiv:2004.04196v2}.
\bibitem{sch-smooth} C.~Scheiderer, \emph{Smooth hyperbolicity cones are second-order cone representable}, \href{https://arxiv.org/abs/2509.17121}{arXiv:2509.17121v2}.
\bibitem{stacks} The Stacks Project Authors, \emph{The Stacks Project}, Tag 0539, \url{https://stacks.math.columbia.edu/tag/0539}.
\bibitem{swan} R.~G.~Swan, \emph{Tarski's principle}, expository notes, \url{https://www.math.uchicago.edu/~swan/expo/Tarski.pdf}.
\end{thebibliography}
\end{document}